\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,enumitem,xcolor}
\usepackage[textwidth=142mm,textheight=218mm,headheight=16pt,footskip=27pt,centering]{geometry}
\usepackage{fancyhdr}
\definecolor{ink}{RGB}{22,48,77}
\definecolor{jade}{RGB}{0,96,89}
\usepackage[colorlinks=true,linkcolor=ink,urlcolor=jade,citecolor=jade,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Entire schemes of shortest Waring decompositions},pdfauthor={David Ganz (contributor)},pdfsubject={Tensor decomposition, realization spaces and varieties of sums of powers}}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\G}{\mathbb G_m}
\newcommand{\KK}{\overline{k}}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\GL}{\operatorname{GL}}

\newcommand{\Hilb}{\operatorname{Hilb}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\VSP}{\operatorname{VSP}}
\newcommand{\pol}{\operatorname{pol}}
\newcommand{\oo}{\mathcal O}
\newcommand{\Ll}{\mathcal L}
\newcommand{\Ww}{\mathcal W}
\newcommand{\Uu}{\mathcal U}
\newcommand{\Dd}{\mathcal D}
\newcommand{\Bb}{\mathcal B}
\newcommand{\Cc}{\mathcal C}
\newcommand{\Rr}{\mathcal R}
\newcommand{\Ss}{\mathfrak S}
\newcommand{\mm}{\mathfrak m}

\newcommand{\tr}{\mathrm t}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\textup{:#1}}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\title{\bfseries\color{ink}Entire schemes of shortest\\ Waring decompositions}
\author{David Ganz \textup{\small (contributor)}}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Fix a field of characteristic zero and a degree $d\ge3$. Every geometrically nonempty affine scheme of finite type occurs, up to a smooth rational factor with a rational point, as the entire scheme of unordered shortest weighted Waring decompositions of a concise absolutely irreducible form of degree $d$. The ordinary rank of its polarization has the same geometric minimum. The result includes the nilpotent structure of the addition fibre. In particular every geometrically integral variety is stably birational to a geometrically integral variety of sums of powers of a cubic.

The construction works in families. Each parameter can enter along a single pure power. With one further pure power, both ranks equal a fixed lower bound $N$ when the prescribed fibre has a rational point and $N+1$ otherwise. We describe the ordering cover, the possible Galois actions on the summands and the local rings along all components.

The proof first isolates the missing entries of a matrix completion by independent row and column coordinates. A specially chosen span of powers then separates the terms of a shortest decomposition. Two absent variable blocks force an ideal of possible mixing coefficients to equal its square, ruling out infinitesimal mixing.
\end{abstract}


\clearpage
\tableofcontents

\section{A realization problem}\label{s:intro}

A polynomial can have several shortest expressions as a sum of powers. One can ask for their number, the dimension of the family they form, or the geometry of that family. We consider the inverse problem. Which schemes can occur as the space of \emph{all} shortest expressions for one polynomial?

Fix a field $k$ of characteristic zero. For a finite-dimensional $k$-space $E$, regard $F\in\Sym^d E$ as a polynomial on $E^*$. A weighted power is a nonzero point of the Veronese cone. Over a field it has the form $c w^d$ with $c\ne0$ and $w\ne0$. We count the point of the cone once, independently of the choice of $w$ and $c$. Let
\[
 \Ww_N(F)=
 \left\{(P_1,\ldots,P_N): P_i\text{ weighted powers},
                     \quad \sum_i P_i=F\right\}
\]
be the scheme fibre of addition. When all geometric lists have distinct terms we use the unordered scheme
\[
                  \Uu_N(F)=\Ww_N(F)/\Ss_N.
\]
The quotient may have rational points that do not lift to ordered rational points. We will keep track of both kinds of points.

\begin{thm}[Whole decomposition scheme]\label{thm:main}
Let $X$ be a geometrically nonempty affine $k$-scheme of finite type. Fix any $d\ge3$. There are a finite-dimensional $E$, a concise absolutely irreducible form $F\in\Sym^d E$, an integer $N$ and a smooth geometrically integral rational affine variety $\Rr$ over $k$ with $\Rr(k)\ne\varnothing$ such that
\begin{equation}\label{eq:main}
              \Uu_N(F)\ \simeq\ X\times_k\Rr .
\end{equation}
The geometric weighted Waring rank of $F$ and ordinary tensor rank of its polarization both equal $N$. For every field extension $K/k$ the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $X(K)\ne\varnothing$.
\item $\Uu_N(F)(K)\ne\varnothing$.
\item $F$ has a length-$N$ expression by weighted powers over $K$.
\item The polarization of $F$ is a sum of $N$ ordinary pure tensors over $K$.
\end{enumerate}
The form may be chosen so that when these conditions fail, both ranks over $K$ are $N+1$.
\end{thm}

Concision means injectivity of the first contraction map of the polarization. The word rational applied to $\Rr$ refers to birational equivalence over $k$ with an affine space. We give $\Rr$ explicitly in Theorem~\ref{thm:product}. The ordering cover also comes entirely from this factor.

One can therefore prescribe components that meet, nilpotents with specified annihilators, or a scheme with no smooth points. A section of a map to $X$ would leave open the possibility of extraneous components. Even a bijection on geometric points would leave the nilpotent structure undetermined. Both issues arise naturally in the proof.

For geometrically integral $X$ the assertion has a consequence in birational geometry. Define $\VSP(F,N)$ to be the reduced closure of the locus of distinct independent length-$N$ supports spanning $F$, inside the Hilbert scheme of points of $\PP E$. This convention follows the study of varieties of sums of powers in \cite{RS,MM}. We specify it because several other compactifications are useful.

\begin{cor}\label{cor:vsp}
For each $d\ge3$ and every geometrically integral $k$-variety $Y$, there is a concise absolutely irreducible degree-$d$ form whose variety of sums of powers at the geometric minimum is geometrically integral and birational over $k$ to $Y\times\A^m$ for some $m$. If $Y$ is smooth projective, every smooth projective model of that variety of sums of powers has points over precisely the extensions over which $Y$ does.
\end{cor}

The proof in Section~\ref{s:vsp} uses an affine open of $Y$. The last assertion requires smooth projective models. No restriction on the singularities at the boundary of the original closure is needed.

\subsection{Parameters and rank jumps}

Given $X\to S=\A^b_k$ affine of finite type, write $X_a$ for its fibre over a point $a$ with values in a field or, more generally, over a test scheme. We need no flatness, dominance or nonemptiness hypothesis in the following statement. Write $R_{\rm W}$ and $R_{\rm ten}$ for weighted Waring rank and rank of the polarization.

\begin{thm}[Families in pure-power directions]\label{thm:family}
There are $F_*\in\Sym^d E$, vectors $w_j\in E$ and an integer $N$ such that
\[
                      F_a=F_*+\sum_{j=1}^b a_j w_j^d
\]
has concise absolutely irreducible geometric fibres. The relative unordered length-$N$ scheme is $X\times_k\Rr$ over $S$, with $\Rr$ as above. The identification commutes with arbitrary base change. Over every extension $K/k$ and $a\in K^b$,
\[
 R_{\rm W}(F_a)=R_{\rm ten}(F_a)=
 \begin{cases}
 N & \text{if }X_a(K)\ne\varnothing,\\
 N+1 & \text{if }X_a(K)=\varnothing .
 \end{cases}
\]
There is a common vector $w_0$ such that $F_a-w_0^d$ has a split length-$N$ decomposition for every $a$. In another system of linear coordinates depending regularly on $a$, each parameter occurs in a single monomial coefficient.
\end{thm}

In a geometrically empty fibre the scheme at length $N$ is empty, and the rank statement concerns the next length. The theorem makes no description of the list scheme at that next length. For a constant family over a point it supplies the last assertion of Theorem~\ref{thm:main}.

\subsection{Context}

The complexity of tensor rank has long made it natural to encode algebraic systems by rank conditions. See H{\aa}stad \cite{Hastad}, Hillar and Lim \cite{HL}, Derksen \cite{Derksen} and Shitov \cite{Shitov}. Particularly relevant here are the conversion of matrix completion into tensor rank and the field-uniform solvability theorem of \cite[Theorem 2]{Shitov}. They motivate the use of a slice whose entries contain the unknowns. The problem for a fibre is that a shortest decomposition can choose its own pivots. Recovering a solution from each choice does not by itself identify those solutions on overlaps.

The distinction between a value, attainment and the geometry of optimizers is also important for approximation. The questions studied by Alter \cite{Alt1,Alt2} motivated us to demand control of every witness. Our parameter spaces are exact addition fibres. We impose neither a choice of norm nor a bound on the size of the terms.

One can compare three versions of a geometric realization problem.
\begin{enumerate}
\item In the spirit of Murphy's law \cite{Vakil}, one can ask to realize a prescribed singularity up to smooth equivalence at some point. For the Hilbert scheme of points see in particular \cite{Jelisiejew}.
\item One can ask to realize an entire scheme as the intersection of a rank locus with a family in the space of inputs. Examples concerning border rank appear in \cite{Ganz5,Ganz3,GanzCub}.
\item One can fix a single input and prescribe its full scheme of optimal witnesses. This is the problem of \eqref{eq:main}.
\end{enumerate}
In the third question the auxiliary parameters used to certify the input cannot simply be discarded. We show that all of them can be isolated in a fixed smooth factor.

Waring decomposition imposes equality of the projective directions in different tensor slots. The issues around ordinary and symmetric ranks are discussed in \cite{CGGLM,ComonCounter}. We prove equality for the forms constructed here by giving a lower bound even with independent slots and matching it with weighted powers. We never assume equality of the two ranks for a general symmetric tensor.

There is a separate distinction between actual decompositions and points of secant or cactus varieties. For the geometry of secants, finite spanning schemes and border apolarity see \cite{Landsberg,BBhigh,BJ,BBap,HMV,BK}. Equations for a closure can have a different scheme structure from equations for the actual witness space. The supports in our minimum lists are reduced and independent. It is the scheme \emph{parametrizing} these supports that can have arbitrary nilpotents.

\subsection{Proof architecture}

A partial matrix with a fixed identity block reads polynomial equations by a Schur complement. Additional coordinates make its missing entries distinguishable in two different ways. In a shortest tensor decomposition the only remaining freedom, besides $X$, is the choice of a basis for a matrix of fixed rank.

An auxiliary space $W$ of powers then absorbs all the unwanted monomials in a symmetrization. We require both a large multiplication image and strong restrictions on low-rank elements of $W$. Extra variables can carry general projections of the powers, making the two requirements compatible.

In a shortest symmetric list, the terms giving the input tensor cannot mix with the terms absorbing unwanted monomials. A field argument first proves this on points. The scheme argument uses an ideal of coefficients and two absent blocks of variables. We then classify the remaining terms by interpolation in one variable.

Finally a pure power can have exactly the same coefficient on the product of all the numbered blocks as a selected monomial. The difference is absorbed by a shear. An extra scalar parameter makes one such power suffice to pay for a failed point condition.

\section{Conventions on lists and changes of base}\label{s:lists}

\subsection{Pure tensors over a ring}

For a vector space $L$, use $\PP L$ for lines. Over a local $k$-algebra $D$ a vector of $L_D=L\otimes_k D$ is called unimodular if it has a unit coordinate. It then generates a free direct summand of rank one. A group of columns is split independent if the map from the free module on those columns admits a left inverse. Over $D$ it suffices that the columns be independent modulo the maximal ideal $\mm$, since then some maximal minor is a unit.

The punctured cone over a Segre variety represents a choice of a line in each factor together with a generator of the product line. On a chart where one tensor entry is a unit, divide the entries along each coordinate fibre through it by that unit to recover normalized factors. In particular a point over $D$ has an expression
\[
                       v_1\otimes\cdots\otimes v_d
\]
in unimodular vectors. Two such expressions of the same point differ by multiplication by units with product one. The same conclusion follows directly by contracting with functionals taking a chosen factor to one.

For $\Sym^d L$ we use the splitting of the tensor quotient by averaging over permutations. The splitting is called $\pol$. Thus $\pol(w^d)=w^{\otimes d}$ and
\begin{equation}\label{eq:polar}
 \pol(w_1\cdots w_d)=\frac1{d!}
 \sum_{\sigma\in\Ss_d} w_{\sigma(1)}\otimes\cdots\otimes w_{\sigma(d)}.
\end{equation}
On the punctured Veronese cone the local descriptions are $c w^d$ with $c\in D^\times$ and $w$ unimodular. Normalizing a chosen unit coordinate of $w$ to one recovers $c$ and all other coordinates regularly by the corresponding pure and mixed entries of \eqref{eq:polar}. In particular there is no need to extract a root of $c$. These descriptions are compatible with arbitrary extension of rings on the respective charts.

\begin{lem}\label{lem:sympure}
If a pure tensor in $L_D^{\otimes e}$ is unimodular and invariant under all slot permutations, it is a unit multiple of the $e$-th tensor power of one unimodular vector.
\end{lem}
\begin{proof}
Each factor is unimodular. In the residue field choose a linear functional nonzero on all factors, avoiding a finite union of proper hyperplanes. This is possible because the residue field contains $k$. Lift it and normalize the factors to have value one, moving the total unit outside the tensor. Contract all but one slot by the functional. Symmetry makes the result independent of the slot and these results are exactly the normalized factors.
\end{proof}

\subsection{Minimum length and ordering}

Write $\Ll_m(T)$ for ordered length-$m$ lists in punctured Segre cones adding to $T$. Similarly use $\Ww_m(F)$ as above. For a family we impose addition in the vector bundle over the parameter scheme. The products of cones are relative products. All these constructions use literal equations, without taking radicals.

\begin{lem}[Independence]\label{lem:ind}
Over a field a shortest list is linearly independent as a list of tensor points. For a shortest ordinary list of order $d\ge2$, the complementary products obtained by deleting one fixed slot are linearly independent as well.
\end{lem}
\begin{proof}
A relation between the points allows one to express one through the others and combine coefficients in their sum, deleting any zero terms. The same argument works with weighted powers. For the second claim write the list as $v_i\otimes B_i$ with the chosen slot first. If $B_j=\sum_{i\ne j}a_i B_i$, replace $v_i$ by $v_i+a_i v_j$ for $i\ne j$ and omit $j$.
\end{proof}

Suppose no geometric fibre can be expressed with fewer than $m$ terms. The list scheme at length $m$ then has split independent columns locally, by the minor test. The ordering action is free and it has a finite \'etale quotient. We recall some details to fix the force of this assertion on nonreduced bases.

First include the cone vertices when writing the affine addition equations over an affine base. Any point using a vertex would give a shorter list over a geometric field. Thus the whole affine scheme lies in the open where vertices are excluded. The same argument excludes all pairwise diagonals and proportional terms. There is no embedded scheme supported solely in an open complement with no points. Taking the finite group invariants of the affine ring gives the quotient. Formation of invariants commutes with arbitrary base change here by the averaging idempotent.

For an explicit local description, take a linear functional on the ambient tensor space separating the $m$ values in the list. Functionals defined over $k$ suffice on a cover, since $k$ is infinite, even when the point has larger residue field. Invert the square of the Vandermonde product of these values. Record their monic degree-$m$ polynomial and interpolate all other coordinates by polynomials of degree $<m$ in the selected one. The inverses of the differences exist on this open. Recovering an ordering amounts exactly to adjoining the ordered distinct roots. This is a finite \'etale torsor of degree $m!$, as one sees by adjoining the roots successively and dividing off the linear factors. The symmetric equations descend by faithful flatness. This argument also shows directly that invariant constructions on lists give morphisms on the quotient. General facts about finite quotients and descent may be found in \cite{MFK,Stacks}.

\begin{rem}\label{rem:local}
All our formulas on local rings are obtained on open charts by inverting unit minors or nonzero coordinates. To prove an asserted vanishing on such a chart we may work in each of its local rings. To prove that inverse morphisms agree on overlaps it suffices to verify the identities there, including nilpotents. Checking only algebraically closed fields would not justify either use.
\end{rem}

\section{Encoding affine equations by completions}\label{s:matrix}

We start with an affine morphism $X\to S=\A^b_k$ of finite type. The parameters are written $a=(a_1,\ldots,a_b)$. The case $b=0$ is allowed. A partial matrix has fixed positions and missing positions. All missing entries are independent coordinates before imposing minors. This last stipulation will allow the use of a separate rank-one slice for each missing entry.

\begin{prop}[Completion with a fixed minor]\label{prop:completion}
There is a rectangular partial matrix $M(a)$ with a specified corner $I_q$, $q\ge1$, such that the scheme of its completions of rank at most $q$ is $X$ over $S$. Each $a_j$ occurs as one fixed entry outside the rows and columns of the corner, with all other prescribed entries constant. The first $q$ columns contain three disjoint copies of $I_q$ in their rows, and the first $q$ rows contain three disjoint copies in their columns.
\end{prop}

\begin{proof}
Choose a presentation of the coordinate algebra of $X$ over $k$, adjoining coordinates $u_j$ for the images of the coordinates of $S$. Thus the equations over $S$ can be taken to consist of equations over $k$ in a tuple $x$ including the $u_j$, and $u_j=a_j$. Express the equations over $k$ by straight-line evaluations of monomials using auxiliary variables for products. Each added equation has the form $y-vw=0$ and eliminates a new variable. We obtain a finite system of polynomials of degree at most two and the distinguished parameter equations, with exactly the original algebra after eliminating the new variables. We may add a dummy variable prescribed to be zero.

\paragraph{A bipartite system.}
Use row and column vertices. For each equation create a fresh row and a fresh column, each carrying a copy of the entire variable tuple. On the edge between these two vertices write its quadratic terms using the row for the first variable in each product and the column for the second. Use the row for the linear terms. In particular the edge for the $j$-th distinguished equation reads $u_j^{\rm row}=a_j$.

For each scalar variable create two further vertices, a central row and a central column, carrying one scalar each. Join them by an equality. Join every equation row to the central column of each coordinate to equate its copy to that coordinate. Do the same for every equation column with the central rows. These are distinct edges because the central vertices are separate from the equation vertices. Eliminating the equalities identifies all copies. In the resulting graph every edge has one prescribed scalar equation
\begin{equation}\label{eq:edge}
                L_{ij}(x_i,y_j)=c_{ij}
\end{equation}
with $L_{ij}$ affine in each argument and $c_{ij}\in k$ or $c_{ij}=a_l$. No pair of vertices carries two equations.

\paragraph{Ordinary row-column products.}
For each edge allocate its own coordinate block of size $1+\dim(x_i)$, with $\dim(x_i)$ the number of coordinates at vertex $i$. On this block the incident row is $(1,x_i)$ and the incident column is the vector of affine functions of $y_j$ giving the coefficients of $L_{ij}$ in that row. All other rows and columns are zero there. Rows and columns from a nonedge have no common contributing block. Each edge product is exactly $L_{ij}$.

Attach to every vertex an additional private block recording its tuple linearly and injectively. All opposite vertices vanish on this block. If necessary enlarge the length to a positive integer $q$ by appending zeros. The possible encoded rows now range over affine linear subspaces of $k^q$, each isomorphic to its original tuple space. The same holds for columns. All these subspaces are defined over $k$ independently of $a$.

\paragraph{Probes.}
Use the matrix
\begin{equation}\label{eq:anchor}
                      M=\begin{pmatrix}
                         I_q & D_1\\ D_2 & D_3
                         \end{pmatrix}.
\end{equation}
Represent row vertices by rows of $D_2$ and column vertices by columns of $D_1$. Leave their coordinates missing. To impose a row equation $xv=c$ defining one of the affine subspaces, add a fresh fixed column $v$ to $D_1$ and prescribe $c$ in the corresponding position of $D_3$. Use a fresh fixed row of $D_2$ for each analogous column condition. Put $c_{ij}$ in $D_3$ at the positions of the original edges. All unused positions of $D_3$ are missing. Finally add two copies of every standard basis row to $D_2$ and every standard basis column to $D_1$, leaving their new intersections in $D_3$ missing.

Elementary elimination with the identity corner over any commutative ring gives
\[
 \begin{pmatrix}I&0\\-D_2&I\end{pmatrix}
 M
 \begin{pmatrix}I&-D_1\\0&I\end{pmatrix}
 =
 \begin{pmatrix}I_q&0\\0&D_3-D_2D_1\end{pmatrix}.
\]
The ideal of $(q+1)$-minors is precisely the ideal of entries of $D_3-D_2D_1$. Indeed each entry is a bordered minor, and the other inclusion follows by expansion. Thus all missing coordinates of $D_3$ are forced and the prescribed ones impose exactly the affine subspaces and \eqref{eq:edge}. Reading the private coordinates and eliminating the copies are inverse regular operations. This proves the claimed isomorphism over $S$.
\end{proof}

\begin{ex}[One nilpotent equation]\label{ex:nil}
Take $X=\Spec k[x]/(x^2)$ and temporarily disregard the extra identity copies. The block
\[
                   \begin{pmatrix}1&y\\x&0\end{pmatrix}
\]
imposes $xy=0$ at rank one. If $x$ and $y$ are simply regarded as independent missing entries, the result has two reduced branches. The equality edges in the construction impose $x=y$ by linear elimination before the scheme is read. The coordinate ring becomes $k[x]/(x^2)$, retaining the tangent direction. Adding a second scalar $a$ in the lower right position gives $x^2=a$ after the same elimination. We will return to this family in Section~\ref{s:examples}.
\end{ex}

\subsection{Why the repeated identity matters}

Call the completed matrix $M(a,z)$, with missing entries $z_1,\ldots,z_h$ at distinct positions $(i_l,j_l)$. Let $M_0(a)=M(a,0)$. Write the original row and column coordinate spaces as $B_0,C_0$, so $M$ is in $B_0\otimes C_0$. A column space is a subspace of $B_0$, and a row space a subspace of $C_0$. These terms refer to images of the two contraction maps.

\begin{lem}\label{lem:three}
On the completion scheme, the column space of $M$ is split free of rank $q$. Any two distinct coordinate vectors of $B_0$ remain split independent modulo this space. Each individual vector remains unimodular in the quotient. The same statements hold for the row space in $C_0$.
\end{lem}
\begin{proof}
The first $q$ columns give a basis since the upper corner is the identity and $D_3=D_2D_1$. Among the three disjoint copies of the identity one avoids both selected coordinates. Projecting to this copy gives a left inverse of the basis map which annihilates both coordinate vectors. Subtract the corresponding projection onto the column space and then read the two coordinates. The resulting functionals pass to the quotient and form a left inverse on the chosen vectors. The proof for one coordinate and the transposed proof are identical.
\end{proof}

The usual completion-to-tensor argument takes the missing matrix units as extra slices. Several units in one row can then be replaced by linear combinations staying pure. We need to rule out this freedom while preserving every coordinate of the completion scheme.

\section{Separating the missing entries}\label{s:sep}

Let $L=k^{2h}$ with coordinate columns $a'_1,\ldots,a'_h,b'_1,\ldots,b'_h$ in that order. We use a copy of $L$ on each side and identify coordinate columns and rows by transpose. Put $B=B_0\oplus L$, $C=C_0\oplus L$ and define
\[
 U_l=\binom{e_{i_l}}{a'_l},\qquad
 V_l=\binom{e_{j_l}}{b'_l},\qquad M_l=U_l V_l^\tr .
\]
Here the two symbols $e$ denote coordinate vectors on the relevant side. Set
\begin{equation}\label{eq:N}
 N_0(a)=\operatorname{diag}(M_0(a),I_{2h}),\qquad
 N(a,z)=N_0(a)+\sum_{l=1}^h z_l M_l,\qquad R=q+2h .
\end{equation}
Both families of vectors are split independent by their last coordinates. The superscript prime on $a'_l$ distinguishes it from the base parameters.

\begin{lem}[Fixed trivializations]\label{lem:big}
The minor of $N(a,z)$ on the first $q$ original coordinates and all the new coordinates on each side is one. The ideal of $(R+1)$-minors cuts out the same completion scheme $X$ as before. On $X$ there are globally defined split injections
\[
             H:k^R\longrightarrow B,\qquad J_0:k^R\longrightarrow C
\]
with entries regular on $X$ such that $N=H J_0^\tr$. Write $P=\im H$ and $Q=\im J_0$. Then the classes $\bar U_l\in B/P$, $\bar V_l\in C/Q$ are unimodular. For $l\ne m$ at least one of the pairs
\[
                  (\bar U_l,\bar U_m),\qquad(\bar V_l,\bar V_m)
\]
is split independent.
\end{lem}

\begin{proof}
The lower right block of $N$ is $D'=I+L_z$ with
\[
                    L_z=\sum_l z_l a'_l(b'_l)^\tr .
\]
Since $(b'_l)^\tr a'_m=0$ for every pair, $L_z^2=0$. In the given ordering $D'$ is triangular with diagonal entries one. Its inverse is $I-L_z$. If $B_z,C_z$ are the upper right and lower left blocks, then
\[
 B_z=\sum_l z_l e_{i_l}(b'_l)^\tr,\qquad
 C_z=\sum_l z_l a'_l e_{j_l}^\tr,\qquad
 B_z(D')^{-1}C_z=0.
\]
The Schur complement is $M(a,z)$, including the original identity block. Applying this computation to the selected minor gives determinant one. Eliminating first $D'$ and then $I_q$ gives the assertion about ideals, as in \eqref{eq:anchor}.

Let $I,J$ be the selected rows and columns and $D_0=N_{I,J}$. Then on $X$ one has the exact identity
\[
     N=N_{:,J}D_0^{-1}N_{I,:},\qquad
     H=N_{:,J},\qquad J_0^\tr=D_0^{-1}N_{I,:}.
\]
The Schur complement of $D_0$ vanishes by the minor equations. The two indicated injections have left inverses using only the same selected coordinates.

Finally the map $(x,y)\mapsto x-B_z(D')^{-1}y$ identifies $B/P$ with the old column quotient. Indeed its kernel is the span of the last $2h$ columns and it sends the other columns to those of $M$. It takes $U_l$ to $e_{i_l}$, again by orthogonality of the two sets of new coordinates. The analogous calculation on the right takes $V_l$ to $e_{j_l}$. The result follows from Lemma~\ref{lem:three}, since two distinct positions differ in a row or a column.
\end{proof}

\subsection{The rank-one directions that remain}

For clarity we state the linear algebra abstractly. Throughout the next lemma we use free modules over a local ring $D$. All inclusions described as split are inclusions admitting a module retraction. The spaces $P,Q$ may depend on the point of the completion scheme, whereas the $M_l$ do not.

\begin{lem}[Separation of pure matrices]\label{lem:sep}
Suppose the two split independent families $U_l,V_l$ and split submodules $P,Q$ satisfy the quotient conditions of Lemma~\ref{lem:big}. Then
\[
               \sum_l D M_l\quad\text{and}\quad P\otimes Q
\]
form a split direct sum inside $B_D\otimes C_D$. If
\begin{equation}\label{eq:pure}
             x\otimes y=\sum_l c_l M_l+D_*,\qquad D_*\in P\otimes Q,
\end{equation}
and $c_i$ is a unit, then $x\otimes y=c_i M_i$, $D_*=0$ and $c_l=0$ for $l\ne i$.
\end{lem}

\begin{proof}
Project the left side of the matrix space modulo $P$. Choose functionals $\nu_l$ dual to the $V_l$ on their span, extended to the ambient module by a splitting. After contraction on the right with $\nu_l$, apply a functional on $B_D/P$ taking $\bar U_l$ to one. These operations recover the coefficient $c_l$ and vanish on $P\otimes Q$. Subtract the recovered sum and project onto $P\otimes Q$ by any splitting. This gives a left inverse for the whole displayed direct sum.

Applying just the first two operations to \eqref{eq:pure} gives
\[
                  \nu_l(y)\bar x=c_l\bar U_l.
\]
For $l=i$ the right side is unimodular. Consequently $\nu_i(y)$ is a unit and $\bar x$ is a unit multiple of $\bar U_i$. The transposed reasoning makes $\bar y$ a unit multiple of $\bar V_i$. If $(\bar U_l,\bar U_i)$ is split independent, a functional taking those two vectors to $1,0$ gives $c_l=0$. If it is the other pair that is split independent, use the transposed reasoning. This eliminates every coefficient except $c_i$, including coefficients in $\mm$.

Now the left projection of \eqref{eq:pure} reads $\bar x\otimes y=c_i\bar U_i\otimes V_i$. Contracting with a functional taking $\bar U_i$ to one forces $y$ itself to be a unit multiple of $V_i$. Projection on the right forces $x$ to be a unit multiple of $U_i$. The coefficient is determined by the left inverse already constructed.
\end{proof}

\begin{rem}
Over a field the lemma describes every pure direction outside $P\otimes Q$. Over a local ring it requires a unit coefficient. We will use it only after inverting a change-of-basis matrix. Each row of that matrix then has such a coefficient at the local point. This is important when two missing positions are in the same original row.
\end{rem}

\section{The full list scheme for a three-way tensor}\label{s:tensor}

Let $A$ have ordered basis $f_0,\ldots,f_h$. Form the tensor
\begin{equation}\label{eq:T}
         T(a)=f_0\otimes N_0(a)+\sum_{l=1}^h f_l\otimes M_l
                    \quad\text{in }A\otimes B\otimes C,
          \qquad r=h+R .
\end{equation}
Write $\Bb_R$ for the variety of ordered $R$ lines forming a direct sum in $k^R$. It is open in $(\PP^{R-1})^R$ and is the quotient of $\GL_R$ by independent column scalings. We will distinguish $\Bb_R$ from its quotient by permutations.

\begin{thm}[Matrix product description]\label{thm:three}
Every ordinary list of $T(a)$ over a field has length at least $r$. Its ordered length-$r$ scheme over $S$ is a disjoint union of $r!/R!$ copies of $X\times\Bb_R$, with pieces of this disjoint union indexed by injections of $\{1,\ldots,h\}$ into the list positions. Its unordered length-$r$ scheme is
\[
                        X\times (\Bb_R/\Ss_R).
\]
At every geometric length-$r$ list the span of the $B\otimes C$ products contains no nonzero pure tensors other than multiples of these products.
\end{thm}

Here and below a disjoint piece in such a formula can have several connected components if $X$ does. All products specifying a family over $S$ use its given map $X\to S$ on the first factor.

\subsection{Substitution and equality}

Consider a list written locally as
\[
                   T(a)=\sum_{i=1}^m x_i\otimes b_i\otimes c_i .
\]
Projection of the $x_i$ to $A/kf_0$ spans that space at every field point, since the $M_l$ are independent. Select a set $I$ of $h$ list positions whose projected columns form a basis. The corresponding determinant open is well defined under unit rescalings. There is a unique functional $\alpha$ with
\[
                \alpha(f_0)=1,\qquad \alpha(x_i)=0\quad(i\in I).
\]
Put $z_l=\alpha(f_l)$. Contraction gives
\begin{equation}\label{eq:contract}
              N(a,z)=\sum_{i\notin I}\alpha(x_i)b_i c_i^\tr .
\end{equation}
The fixed size-$R$ minor has determinant one. Over a field this proves $m\ge h+R$. If $m=r$ the larger minors vanish, since the right side factors through a free module of rank $R$. This reasoning works over the local rings of the determinant open, giving a morphism to $X$ by Proposition~\ref{prop:completion} and Lemma~\ref{lem:big}.

Conversely a point of $X$ gives the identity
\begin{equation}\label{eq:listform}
 T(a)=\sum_{l=1}^h(f_l-z_l f_0)\otimes M_l
                         + f_0\otimes N(a,z).
\end{equation}
The fixed factorization $N=H J_0^\tr$ expresses the last matrix by $R$ products, so the lower bound is attained at every such point. These arguments are the familiar substitution step in a rank reduction. We now prove that \eqref{eq:listform} accounts for the entire equality case.

\subsection{Recovering every pivot}

Work over a local ring of the determinant open at length $r$. The selected size-$R$ minor in \eqref{eq:contract} is a product of two square coordinate matrices and the diagonal matrix with entries $\alpha(x_i)$ for $i\notin I$. Its determinant is a unit. Each of these matrices is invertible by the adjugate identity, so every $\alpha(x_i)$ for $i\notin I$ is a unit. Furthermore the $b_i$ and $c_i$ for those positions are bases of $P$ and $Q$ respectively. For example, restriction to the selected columns on the right expresses $H$ as the column matrix of the $b_i$ multiplied by an invertible matrix.

Let $M'_i=b_i c_i^\tr$. In the slices numbered $1$ through $h$ we have
\[
                M_l=\sum_{i\in I} x_{li}M'_i+
                              \sum_{i\notin I}x_{li}M'_i ,
\]
where $x_{li}$ is coordinate $l$ of $x_i$. Invert the first coefficient matrix. Each $M'_i$ for $i\in I$ is now in
\[
                  \sum_l D M_l + P\otimes Q
\]
and the coefficient matrix on the $M_l$ is invertible. By Lemma~\ref{lem:sep} each of these products is a unit multiple of precisely one $M_l$. No two use the same $l$, by invertibility after reduction to the residue field.

The $R$ products for $i\notin I$ are diagonal matrix units in the two residual bases and hence split independent in $P\otimes Q$. Comparison in the direct sum of Lemma~\ref{lem:sep} shows that $x_i$ is a multiple of $f_0$ for $i\notin I$. For the pivots absorb the units into their first factors. The first factor corresponding to $M_l$ has image $f_l$ modulo $kf_0$, and is annihilated by $\alpha$. It must be $f_l-z_l f_0$. This proves the asserted normal form over the entire local ring.

\subsection{Independence of charts and passage to the quotient}

The proof has made a pivot position intrinsic. Its first line has nonzero image modulo $kf_0$ and the image singles out a unique basis line. These statements hold identically on open neighborhoods by the unit calculations. On an overlap of two determinant opens, any set of $h$ independent projected columns must use all of those positions. Therefore the functional $\alpha$, the point $z$ and the marking by $l$ agree identically. Even the coefficients in the $f_0$ direction agree over a nonreduced intersection.

For each injection of the labels, the locus with that marking is open. Its complement is the union of the other marking opens, so it is closed as well. On such a piece order the residual positions by their natural list order. Choose residual left lines via $H$ from an ordered projective basis in $\Bb_R$. Locally choose a basis matrix $D_1'$ representing these lines. Then
\[
                    N=(H D_1')((D_1')^{-1}J_0^\tr).
\]
The $R$ products are read column by row. Independent changes of column scales cancel from those products. Conversely the left lines of any decomposition recover the projective basis by the left inverse of $H$, and the displayed identity forces the scaled right rows. The maps are regular and inverse.

The action of $\Ss_r$ on the markings is transitive. The stabilizer of one marking is $\Ss_R$ on the residual positions and acts trivially on $X$. Taking the quotient gives the formula of Theorem~\ref{thm:three}. Finally, over a field, a pure matrix in the product span with a nonzero pivot coefficient is handled by Lemma~\ref{lem:sep}. A matrix with only residual coefficients is diagonal in the indicated bases. Its rank is the number of nonzero diagonal entries. This proves the last assertion of the theorem. \hfill$\square$

\begin{cor}\label{cor:threefield}
The factor $\Bb_R/\Ss_R$ is smooth, geometrically integral and rational, and has a split rational point. Over every field extension, existence of an unordered length-$r$ point is equivalent to existence of an ordered one and to solubility of the original system.
\end{cor}
\begin{proof}
The permutation quotient is finite \'etale on the basis locus. On a dense affine chart normalize a common coordinate to one. For $R\ge2$ require the next coordinate to take distinct values on the $R$ lines. This open is nonempty by a Vandermonde basis. The monic polynomial of these values and the coefficients interpolating the other coordinates are free parameters subject to open conditions. This proves rationality as in Section~\ref{s:lists}. For $R=1$ the factor is a point. The standard basis gives a split point without any chart restriction.
\end{proof}

\section{A span of powers with two competing properties}\label{s:sparse}

Fix $d\ge3$, set $e=d-1$ and let $V_1,\ldots,V_d$ be nonzero finite-dimensional vector spaces. For now no tensor in their product is needed. Put
\[
       V'=\bigoplus_{j=1}^d V_j,\qquad V=V'\oplus U,\qquad n=\dim U .
\]
The summands $V_j$ are called numbered blocks. The support of a monomial is the set of numbered blocks it uses. Variables from $U$ are ignored. The support of a vector of $V$ is defined by its nonzero numbered projections. Write
\[
 J=\ker\!\left(\Sym^d V\longrightarrow
                         V_1\otimes\cdots\otimes V_d\right),
\]
where the map takes the multihomogeneous part of degree one in each numbered block, with no factorial normalization. Thus $J$ is spanned by the monomials missing some numbered block.

For $Q\in\Sym^e V$ the first flattening means contraction of one slot of $\pol(Q)$ by $V^*$, with values in $V^{\otimes(e-1)}$. We will also use the transposed flattening, whose image is in $V$. Their ranks are equal.

\begin{prop}[Choice of powers]\label{prop:sparse}
With $n$ sufficiently large one can choose $l_1,\ldots,l_s\in V$ over $k$, supported on at most $d-2$ numbered blocks each, such that $W=\langle l_i^e\rangle$ satisfies all of the following.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The powers are independent and $VW=J$ under polynomial multiplication.
\item The scheme in $\PP V$ defined by $l^e\in W$ consists of exactly the $s$ reduced $k$-points $[l_i]$.
\item Over every extension field, any element of $W$ of first flattening rank at most two is a linear combination of at most two of the displayed powers.
\end{enumerate}
\end{prop}

A large multiplication image is easy to obtain by taking all allowable powers. Doing so leaves positive-dimensional families in (b). The role of $U$ is to separate directions without losing multiplication surjectivity.

\subsection{Spanning the unwanted monomials}

Fix bases and let $W_+$ be the span of degree-$e$ monomials with support size between $1$ and $d-2$. Put $m=\dim W_+$. With the numbered spaces fixed, $m=O(n^{e-1})$. Indeed each such monomial contains at least one numbered variable. Powers of vectors supported on at most $d-2$ blocks project onto a spanning set of $W_+$. To see this, on any allowed coordinate subspace pure powers span the corresponding symmetric power by the polarization identity. Project away $\Sym^e U$ and sum these spanning sets.

Select $m$ powers with projections forming a basis. Keep their numbered parts fixed and allow their $U$ coordinates to vary. The basis condition is a nonempty open condition on these coordinates. Choose $n$ a large multiple of $e$ and set
\[
             D_e=\binom{n+e-1}{e},\qquad
             s=m+D_e-(n/e)^e .
\]
Add $D_e-(n/e)^e$ powers from $U$ whose products with $U$ span $\Sym^{e+1}U$. Here is a construction proving that this is a nonempty open condition too.

Temporarily split $U$ into $e$ equal summands. In degree $e$ the subspace spanned by monomials missing a summand has codimension $(n/e)^e$. It has a basis of powers by the same polarization argument. Every monomial of degree $e+1$ is a variable times one of these missing-summand monomials. Indeed if it uses every summand, some summand occurs just once since $e+1<2e$. Remove that variable. This proves the spanning assertion and hence its persistence on an open set. These temporary summands will play no further role.

\begin{lem}\label{lem:multiply}
For the indicated choices the products of the $s$ powers with $V$ span $J$.
\end{lem}
\begin{proof}
The containment in $J$ follows by support. Pure $U$ monomials have already been dealt with. For a monomial with exactly one numbered variable counted with multiplicity, remove one $U$ variable. The remainder is in $W_+$ since $e\ge2$. Express it by the first $m$ powers up to a pure $U$ error. Multiplication back leaves only a pure $U$ error, so this case is proved.

For any other monomial of $J$, remove a factor leaving between one and $d-2$ numbered blocks. When there are $d-1$ blocks, remove a singleton, which exists since $d<2(d-1)$. For at most $d-2$ blocks, removing a factor can keep a numbered variable because we have at least two counted with multiplicity. Again lift the remainder via the first $m$ powers. The error after multiplication back contains at most one numbered variable counted with multiplicity, a case just proved.
\end{proof}

\subsection{A uniform exclusion of low flattening rank}

The difference $D_e-s=(n/e)^e-m$ grows faster than $n$, including when $e=2$. Take $n$ large enough that
\begin{equation}\label{eq:size}
             D_e-s\ge 3n,\qquad 3n-6>2n+e+1.
\end{equation}

\begin{lem}\label{lem:general}
Let $p_1,\ldots,p_s$ be general vectors of $U$ with \eqref{eq:size}. Their $e$-th powers are independent, the span meets $p_i^{e-1}U$ only in the line of $p_i^e$ for each $i$, and every combination with at least three nonzero coefficients has first flattening rank at least three.
\end{lem}
\begin{proof}
Work first over $\KK$. Pure powers span $\Sym^e U$, hence successive general choices are independent up to $D_e$ vectors. Fix $p_i\ne0$. The affine tangent space at $p_i^e$ is $p_i^{e-1}U$, of dimension $n$. The other powers are independent modulo this fixed space on a nonempty open, since all powers span the quotient and $s-1\le D_e-n$. Take the finite intersection of these opens.

Fix a support of size $t\ge3$, relabeled $1,\ldots,t$. A symmetric tensor of flattening rank at most two belongs to the symmetric power of a space of dimension at most two. Indeed the image of the transposed flattening contains the tensor in that slot, and symmetry places it in that same subspace in each slot. In adapted bases the intersection of these conditions is its tensor power.

Consider the locally closed incidence given by
\begin{equation}\label{eq:bad}
             \sum_{i=1}^t c_i p_i^e
                =\sum_{j=0}^e b_j v^j w^{e-j},\qquad c_i\ne0,
\end{equation}
with $v,w\in U$ and arbitrary scalar coefficients $b_j$. This also includes tensors supported on just one line and the zero tensor. If the image in $U^t$ were dense, some irreducible component with its reduced structure would dominate $U^t$. In characteristic zero, at a general smooth point of that component the differential to $U^t$ is onto by generic smoothness \cite[III, \S10]{Hartshorne}. We use the reduced component only to exclude a dense set of bad choices of $p_i$.

Fix the base point of this differential. Differentiate \eqref{eq:bad}, then pass to the vector space quotient by the span of the $p_i^e$ at the fixed point. This kills changes in the $c_i$. Independent changes in the $p_i$ give the entire image of
\[
                         \sum_{i=1}^t p_i^{e-1}U
\]
since $e c_i\ne0$. On the right there are only $2n+e+1$ parameters. Thus the dimension of the image is at most $2n+e+1$.

Take just the first three tangent spaces. Their sum $L$ has dimension at least $3n-3$. Use the three independent vectors as coordinate vectors. At $e=2$ there is one common monomial for each pair and no triple overlap. For $e>2$ the three sets of monomials are disjoint. Conditional on these three vectors, the other $t-3$ general powers are independent modulo $L$ by $D_e-3n\ge s$. Consequently
\[
        L\cap\langle p_1^e,\ldots,p_t^e\rangle
                  =\langle p_1^e,p_2^e,p_3^e\rangle.
\]
The dimension after quotienting is at least $3n-6$, contrary to \eqref{eq:size}. Removing the closures of the images for all finitely many supports gives the required nonempty open.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sparse}]
All projections $p_i$ to $U$ can be varied independently, including those of the first $m$ vectors with fixed numbered parts. The conditions of Lemmas~\ref{lem:multiply} and \ref{lem:general} hold on intersecting nonempty opens of that same affine parameter space. There are choices over $k$ because $k$ is infinite and $k$-points are dense even after scalar extension. Excluding all points of the incidences \eqref{eq:bad} over $\KK$ for the fixed choices excludes them over any further field, by finite type and the Nullstellensatz. More explicitly, a solution over any extension gives a nonempty finite-type $k$-scheme after adjoining inverses to the nonzero coefficients. Such a scheme would have a geometric point over $\KK$.

Projection of $W$ into $\Sym^e U$ is injective. Projection cannot raise flattening rank. This proves (a) and (c). A combination of two powers of independent vectors with both coefficients nonzero has flattening rank two, as is seen in coordinates on their span. It follows that the only geometric power points in $W$ are the specified ones.

A tangent vector to the inverse image of $\PP W$ under the Veronese map at $[l_i]$ is represented by $v$ with $l_i^{e-1}v\in W$. Its projection is in the intersection of the span of the $p_j^e$ with $p_i^{e-1}U$. By Lemma~\ref{lem:general} it is a multiple of $p_i^e$. Injectivity on $W$ gives $l_i^{e-1}v\in k l_i^e$ after working over the field of the point. Hence $v$ is a multiple of $l_i$ and the projective tangent space vanishes. Nakayama's lemma applied to the maximal ideal shows that the point is reduced. This proves (b).
\end{proof}

\begin{cor}\label{cor:onepower}
For any local $k$-algebra $D$, a unimodular pure tensor in $W_D\subset V_D^{\otimes e}$ is a unit multiple of a unique $l_i^{\otimes e}$. This holds also over every nonzero local quotient of $D$.
\end{cor}
\begin{proof}
Lemma~\ref{lem:sympure} gives a power direction. The defining inverse image of Proposition~\ref{prop:sparse}(b) is a disjoint union of copies of $\Spec k$. A map from the spectrum of a local ring to that union lands in one summand. Normalizing in a unit coordinate proves the assertion about tensors.
\end{proof}

\section{Symmetrization with a sharp lower bound}\label{s:sym}

Use $V_1=A,V_2=B,V_3=C$ from Section~\ref{s:tensor} and $V_j=k g_j$ for $4\le j\le d$. If $d=3$ no extra factors occur. Extend $T(a)$ by the product of the fixed $g_j$. Keep the name $T(a)$ for the resulting tensor and its polynomial in $\Sym^d V$ obtained by multiplying across distinct blocks. A list of pure tensor points for the extended tensor is canonically a list for the original tensor, since a one-dimensional factor with fixed basis just contributes its scalar to the product. This works on punctured cones over rings.

Use Proposition~\ref{prop:sparse}. Write $Z=W^*$ with basis $y_i$ dual to $l_i^e$, $E=V\oplus Z$ and
\begin{equation}\label{eq:F}
        F(a)=d!\,T(a)+F^{\rm aux},\qquad
        F^{\rm aux}=d\sum_{i=1}^s y_i l_i^{e},\qquad N=r+ds .
\end{equation}
We first use this family with varying monomial coefficients. Section~\ref{s:pencil} will put it into pure-power directions.

A \emph{transversal} means a choice of one projection in each of the $d$ tensor slots onto $d$ distinct numbered blocks, in any order. On every transversal the polarization of the first term of \eqref{eq:F} is $T(a)$ in the indicated order. In the second term there is one $Z$ slot. In each position of that slot the tensor is the insertion of
\begin{equation}\label{eq:oneZ}
                           C_W=\sum_i y_i\otimes l_i^{\otimes e}.
\end{equation}
The factors $d!$ and $d$ in \eqref{eq:F} are required by \eqref{eq:polar}.

\begin{lem}\label{lem:concise}
All geometric forms \eqref{eq:F} are concise and absolutely irreducible, regardless of the values of the entries of $T(a)$.
\end{lem}
\begin{proof}
The $l_i$ span $V$. Indeed, on passing to the quotient by their span, all of $VW$ goes to zero. Since $VW=J$ contains the $d$-th power of each coordinate vector, the quotient has no nonzero coordinate image. Now a directional derivative in $V^*\oplus Z^*$ that vanishes must first vanish on every $l_i$ by the coefficients of the independent $y_i$. Its $V^*$ part is zero. Independence of the $l_i^e$ then forces the $Z^*$ part to vanish.

Over the algebraic closure the polynomial has total degree one in the variables $y_i$. In a factorization, one factor would have degree zero in them, hence divide each coefficient $d l_i^e$. These coefficients have no common nonconstant divisor since the $l_i$ include two independent vectors.
\end{proof}

\subsection{Deleting disjoint sets of terms}

\begin{lem}[Slot elimination]\label{lem:elim}
Over every field an ordinary decomposition of $\pol(F(a))$ uses at least $ds+r$ terms. At equality one can choose disjoint sets $I_p$ of $s$ positions for $p=1,\ldots,d$ such that the $Z$ projections in slot $p$ of the terms in $I_p$ are a basis of $Z$. On the resulting determinant opens there are independent shears in the slots making these terms purely $Z$ in their chosen slot. The other $r$ terms then give a length-$r$ list of $T(a)$ on every transversal.
\end{lem}

\begin{proof}
In the first slot the $Z$ projections span $Z$ by \eqref{eq:oneZ} and independence of the $l_i^e$. Choose $s$ of them giving a basis. There is a unique linear map $S_1:Z\to V$ carrying these basis vectors to the $V$ parts of their respective factors. Apply the map
\[
                        v+z\longmapsto v-S_1z
\]
to this slot. The $s$ chosen terms disappear. All one-$Z$ slices in later slots are unchanged since no two slots of the original tensor are in $Z$. The same choice can be made in the next slot among the terms still present. Continue through slot $d$.

The final pure-$V$ tensor differs from $\pol(d!T(a))$ by terms with one inserted vector and $e$ remaining slots in $W$. Every such insertion projects to zero on every transversal, since each $l_i$ uses at most $d-2$ numbered blocks. The terms left after the deletions thus supply a list, possibly including zeros, representing $T(a)$. Theorem~\ref{thm:three} forces at least $r$ of them.

At equality there are $r$ remaining positions. Instead of deleting, use the invertible slot maps
\begin{equation}\label{eq:shear}
                  v+z\longmapsto v-S_pz+z
\end{equation}
with the same choices. A chosen term has pure $Z$ factor in its slot and does not contribute on a transversal. The map $S_p$ is invariant under rescaling of its chosen factors and varies regularly where the corresponding projected determinant is invertible. The choices can be retained on that open because they use distinct list positions. The calculation after the shears is an identity there over rings.
\end{proof}

\begin{cor}\label{cor:resfull}
Call the positions outside $\bigcup_p I_p$ residual. In each slot the sheared $V$ factor of every residual term has nonzero projection to each numbered block at geometric points. On local rings these projections are unimodular.
\end{cor}
\begin{proof}
Each slot-block choice extends to a transversal. A zero factor there would shorten a length-$r$ decomposition of $T(a)$. The residue field test gives the local assertion.
\end{proof}

\subsection{Matching the lower bound}

We give the normalization of a binary identity because we will need its converse with nonreduced coefficients. Distinct configuration coordinates over a ring will always mean that their differences are units.

\begin{lem}[Centered interpolation]\label{lem:center}
Let $t_1,\ldots,t_d$ be distinct and put
\[
                \omega_j=\prod_{m\ne j}(t_j-t_m)^{-1}.
\]
Then
\[
  \sum_{j=1}^d\omega_j t_j^b=
     \begin{cases}
       0&0\le b<d-1,\\
       1&b=d-1,\\
       \sum_j t_j&b=d .
     \end{cases}
\]
If $\sum_j t_j=0$ then for any $x,l$ one has
\begin{equation}\label{eq:center}
                 \sum_j\omega_j(x+t_j l)^d=d\,x l^{d-1}.
\end{equation}
\end{lem}
\begin{proof}
Interpolate the remainder of $T^b$ modulo $\prod_j(T-t_j)$ and read its coefficient of $T^{d-1}$. In the case $b=d$ subtract the monic product once. The binomial expansion gives the last identity.
\end{proof}

For a single binary monomial the complex rank is also covered by the monomial formula in \cite{CCG}. Here the identity is valid already over $k$. For example one may use $1,\ldots,d$ translated by their mean. The lower bound for a sum of many such terms comes from slot elimination.

\begin{prop}\label{prop:attain}
Over any extension field $K$, existence of an ordinary length-$N$ expression of $\pol(F(a))$ implies $X_a(K)\ne\varnothing$. Conversely such a point gives a split weighted length-$N$ expression of $F(a)$.
\end{prop}
\begin{proof}
Use one transversal in Lemma~\ref{lem:elim} and decode by Theorem~\ref{thm:three}. Conversely take the length-$r$ tensor list supplied by \eqref{eq:listform}. For each term with factors $w_j\in V_j$ take the $d$-th power of their sum. Call the sum of the resulting powers $G$. Its transversal agrees with $T(a)$, so $d!T(a)-G\in J$. Choose $v_i\in V$ with
\begin{equation}\label{eq:absorb}
                  d!T(a)-G=d\sum_i v_i l_i^e
\end{equation}
by Proposition~\ref{prop:sparse}(a). Thus $F(a)-G=d\sum_i(y_i+v_i)l_i^e$. Apply \eqref{eq:center} independently for each $i$. All directions and weights are defined over $K$ and all terms are nonzero.
\end{proof}

\section{Separation in every shortest list}\label{s:no}

Slot elimination supplies a large collection of determinant opens. A priori, a term remaining after elimination could have nonzero $Z$ parts in the original slots. Even if they vanish at every point they could carry nilpotent coefficients. We rule out both possibilities. The argument in this section works for ordinary tensor lists. Symmetry of the individual terms will be used in the following section.

\begin{thm}[No mixing]\label{thm:nomix}
On any determinant open of Lemma~\ref{lem:elim} at length $N$, the $r$ residual terms belong scheme-theoretically to $V^{\otimes d}$. The other terms have a unimodular $Z$ projection in at least one factor locally. In particular the residual positions are independent of all allowable elimination choices.
\end{thm}

\subsection{A one-slot equation}

Factor the terms in a local chart, absorbing weights into the factors. Use the shears of \eqref{eq:shear} and denote the sheared factor in position $t$ and slot $q$ by $v_{tq}+z_{tq}$ with $v_{tq}\in V$ and $z_{tq}\in Z$ over the coefficient ring. Thus $v_{tp}=0$ for $t\in I_p$. Let $D_0'$ denote the set of residual positions. Fix one slot $p$, a pivot $*\in I_p$ and the functional $\beta\in Z^*$ dual to $z_{*p}$ in the basis of that pivot group. Put
\[
                 c_t=\beta(z_{tp})\quad(t\in D_0').
\]
Take the component with exactly one $Z$, in slot $p$, and contract there with $\beta$. The result is
\begin{equation}\label{eq:mix}
 Q=\bigotimes_{q\ne p}v_{*q}
            +\sum_{t\in D_0'}c_t\bigotimes_{q\ne p}v_{tq}
                     \quad\in W .
\end{equation}
Indeed the one-$Z$ component of the original tensor is unchanged by all the shears. A pivot of a different slot is pure $Z$ in that slot, and a different pivot of the same slot is killed by $\beta$. Varying $*$ at fixed $p$, the elements $Q$ form a basis of $W$ by \eqref{eq:oneZ}. In particular $Q$ is unimodular, including over rings.

\subsection{At most one residual coefficient over a field}

For any injection $\iota$ from the $e$ slots other than $p$ to the $d$ numbered blocks, project each factor in these slots to its indicated block. Write $\pi_j$ for projection to block $j$. Then \eqref{eq:mix} becomes
\begin{equation}\label{eq:inject}
 0=\bigotimes_{q\ne p}\pi_{\iota(q)} v_{*q}
       +\sum_{t\in D_0'} c_t \bigotimes_{q\ne p}\pi_{\iota(q)}v_{tq}.
\end{equation}
The zero follows from the support bound on every $l_i$. The products on the right indexed by $t$ are independent over every residue field. To see this, complete the injection by assigning the omitted block to slot $p$. The residual products in \eqref{eq:inject} are the complementary products in a shortest list on that transversal. Apply Lemma~\ref{lem:ind}.

Now work over a geometric field and take an injection omitting block $A$. Under the identifications of the one-dimensional slots, the residual products are the $B\otimes C$ products in Theorem~\ref{thm:three}, up to nonzero scalars. If the first product in \eqref{eq:inject} is zero, all $c_t$ vanish. Otherwise that product is a nonzero pure element in the span. The last assertion of Theorem~\ref{thm:three} and independence force exactly one $c_t$ to be nonzero. This use of rigidity requires only the one omitted block $A$.

\subsection{The single-coefficient case}

Suppose the surviving coefficient is $c=c_t\ne0$. Write $v_q=v_{tq}$ and $u_q=v_{*q}$ for $q\ne p$. In every injection the residual product is nonzero by Corollary~\ref{cor:resfull}. Hence all $\pi_j u_q$ are nonzero and for each $q,j$ there is a unique scalar $\lambda_{qj}\ne0$ with
\[
              \pi_j u_q=\lambda_{qj}\pi_j v_q,\qquad
              \prod_{q\ne p}\lambda_{q,\iota(q)}=-c.
\]
This uses equality of nonzero pure tensors in \eqref{eq:inject}. Compare indices $j,j'$ at the same slot $q$. The other $d-2$ slots may be assigned bijectively to the $d-2$ remaining blocks. Comparing the two products gives $\lambda_{qj}=\lambda_{qj'}$. Thus the multiplier depends only on $q$.

It follows that the two products cancel on \emph{every} projection to numbered blocks, including projections with repetitions. Equivalently, writing $\pi':V\to V'$ for the projection dropping $U$, we have
\[
        (\pi')^{\otimes e}Q=0,\qquad
        Q=\bigotimes_{q\ne p}u_q+c\bigotimes_{q\ne p}v_q\ne0.
\]
We exploit the low flattening rank of this particular expression for $Q$.

\begin{lem}\label{lem:twopowers}
If $0\ne Q\in W$ has flattening rank at most two and $(\pi')^{\otimes e}Q=0$, the image of each flattening to a single slot is contained in $U$ plus at most $d-2$ numbered blocks.
\end{lem}
\begin{proof}
By Proposition~\ref{prop:sparse}(c) at most two displayed powers occur. With one power, its numbered projection vanishes. With two nonzero coefficients, either both projected powers vanish or the two projected vectors are proportional. Indeed two nonproportional vectors give independent powers by evaluation with separating linear forms. In both cases the two vectors involved have their numbered parts supported in a common set of size at most $d-2$. Their span contains each of the asserted images.
\end{proof}

If in some slot the complementary products of $\bigotimes u_q$ and $\bigotimes v_q$ are independent, the flattening to this slot has $v_q$ in its image. This contradicts the lemma, since $v_q$ has nonzero projection to every numbered block. Otherwise the complementary products are proportional for every slot. There are $e\ge2$ slots, so for each factor choose a different slot to omit. The proportionality of the complementary products implies proportionality of the corresponding factors. The two entire products are therefore proportional. Their sum with coefficients $1,c$ is nonzero, so again the image contains a factor $v_q$. This contradiction proves $c_t=0$ for every residual position at every geometric point.

\subsection{Infinitesimal separation}

We keep $p$ and $*$ fixed and use a local ring $D$ of the determinant open. Let
\[
                        I=(c_t:t\in D_0')\subset D .
\]
The field argument applied over an algebraic closure of the residue field gives $I\subseteq\mm$. We must show $I=0$.

Modulo $I$, equation \eqref{eq:mix} says that $Q$ is a pure tensor in $W$. Its unimodularity survives since it is a basis element over $D$. Thus Corollary~\ref{cor:onepower} over $D/I$ shows that all $v_{*q}$ for $q\ne p$ are multiples of the same fixed $l_i$ modulo $I$. This step uses the scheme structure of the inverse image of $\PP W$.

Choose two distinct numbered blocks outside the support of $l_i$. They exist because this support has size at most $d-2$. Choose an injection $\iota$ whose image contains both, possible since $e\ge2$. The first product in \eqref{eq:inject} now has entries in $I^2$, since factors in two different slots vanish modulo $I$. The residual columns in this equation have a unit maximal minor by the complementary-product independence over the residue field. Multiplying by a left inverse gives
\[
                  c_t\in I^2\quad\text{for all }t,\qquad I=I^2.
\]
As $I$ is finitely generated and $I^2\subseteq\mm I$, Nakayama's lemma gives $I=0$. This is the usual local form of Nakayama's lemma, for instance \cite{Eisenbud}.

Run this argument separately for each $*$ and each $p$. The dual functionals used for fixed $p$ are a basis. Hence $z_{tp}=0$ in all residual positions, as an identity over $D$. The shears did not change any $Z$ projection. In the original list each pivot position still has a unimodular $Z$ projection in its assigned slot. This proves Theorem~\ref{thm:nomix}. \hfill$\square$

\begin{rem}\label{rem:nil}
The ideal $I$ is generated by the coefficients of a single equation \eqref{eq:mix}. It is unnecessary to lift a solution order by order or to assume the parameter ring reduced. In particular the argument works in a family whose input scheme has a nilpotent supported only at a special parameter. Replacing $D/I$ by the residue field in the power-direction step would only give a product in $\mm^2$, which need not be contained in $\mm I$.
\end{rem}

\begin{ex}[The cubic case]
For $d=3$ the complementary products are matrices. The injection omitting $A$ first reads the $B,C$ factors. The other five injections supply proportionalities on $A,B,C$ in either slot. Each $l_i$ uses at most one of these blocks, so the final projection in the ideal argument may use the other two. This illustrates why the use of all transversals and the use of one special transversal are different parts of the proof.
\end{ex}

\section{Classifying the auxiliary Waring lists}\label{s:aux}

We classify the shortest weighted lists of $F^{\rm aux}$ from \eqref{eq:F}. The preceding separation theorem is not needed for this classification. The only properties of the $l_i^e$ used here are independence and the reduced power-direction assertion of Proposition~\ref{prop:sparse}(b).

Define the linear space
\[
 \mathcal K=\ker\left(V^s\longrightarrow\Sym^d V,\quad
                    (v_i)\longmapsto d\sum_i v_i l_i^e\right)
\]
and the configuration space
\[
 \Cc_d=\left\{(t_1,\ldots,t_d)\in\A^d:
              \sum_j t_j=0,\ \prod_{j<m}(t_j-t_m)\ne0\right\}.
\]
Let $\overline{\Cc}_d$ denote the quotient by $\Ss_d$, with the bar indicating unordered configurations rather than a compactification. It is the open of monic polynomials
\[
              T^d+b_2T^{d-2}+\cdots+b_d
\]
with nonvanishing discriminant. This follows from elementary symmetric functions, or the ordered-root description in Section~\ref{s:lists}.

\begin{thm}[Auxiliary factor]\label{thm:aux}
Both geometric ranks of $F^{\rm aux}$ equal $ds$. Its unordered shortest weighted scheme is
\[
                         \mathcal K\times\overline{\Cc}_d^{\,s}.
\]
An ordering within each of the $s$ canonically distinguished groups replaces each unordered configuration by $\Cc_d$. The terms of group $i$, in such an ordering, are
\begin{equation}\label{eq:auxlist}
    \left(\prod_{m\ne j}(t_{ij}-t_{im})^{-1}\right)
        (y_i+v_i+t_{ij}l_i)^d,\qquad 1\le j\le d .
\end{equation}
All have nonzero $Z$ projection in their directions.
\end{thm}

\subsection{Recovering the groups}

Slot elimination with the input part omitted still requires $s$ pivots per slot. Formula \eqref{eq:center} exhibits $ds$ terms and shows the claimed rank. Consequently at equality all terms are pivots, partitioned on an open into $I_1,\ldots,I_d$. Perform the slot shears \eqref{eq:shear}. The terms will no longer be powers after these different slot changes, but their $Z$ projections do not change.

On a local ring of the open, for fixed $p$, equation \eqref{eq:mix} now reads simply
\[
                   Q_*=\bigotimes_{q\ne p}v_{*q}\in W,\qquad *\in I_p .
\]
The $Q_*$ are a basis, as before. Each is a unit multiple of $l_i^{\otimes e}$ by Corollary~\ref{cor:onepower}, and each $i$ occurs once in this group of $s$ pivots. The identity \eqref{eq:oneZ} implies by duality that the $Z$ direction of the corresponding pivot at $p$ is exactly $[y_i]$, over the local ring. This inference identifies the direction even when the other slots are still sheared.

Return to the original Waring list. Its equal projective directions in every slot imply that each pivot of type $i$ has the form
\[
                        c_{ip}(y_i+x_{ip})^d,\qquad x_{ip}\in V_D,
\]
with $c_{ip}$ a unit. We normalized the coefficient of $y_i$ in the direction to one. There is exactly one such term for every pair $(i,p)$. For fixed $i$ this is a group of $d$ terms distinguished from all other groups by its original $Z$ direction. The assignment of these $d$ terms to slots is only an ordering.

\subsection{Differences and means}

Fix $i$ and two slots $p\ne q$. The shear in slot $q$ sends $y_i$ to $y_i-x_{iq}$, because the chosen pivot of type $i$ in that slot is normalized to $y_i+x_{iq}$. The $V$ part of the sheared term indexed by $p$ in slot $q$ thus has direction $x_{ip}-x_{iq}$. More precisely, after putting the scalar weight on slot $p$, the other factors have exactly these $V$ parts. The complementary product just proved to be a unit multiple of $l_i^{\otimes e}$ shows
\[
                    x_{ip}-x_{iq}\in D^\times l_i .
\]
This conclusion is valid over the full local ring since each factor of a unimodular pure tensor has its line determined by contractions. Define
\[
              v_i=\frac1d\sum_p x_{ip},\qquad
              x_{ip}=v_i+t_{ip}l_i.
\]
These scalars exist by the difference equations and are unique since $l_i$ is fixed and nonzero. They sum to zero and their pairwise differences are units. The maps are regular, for example by using a fixed functional taking $l_i$ to one.

\subsection{Weights and the only remaining equation}

Write $Y_i=y_i+v_i$ for a moment. The vectors $Y_i$ together with a basis of $V$ are a new basis of $E_D$, since the change adds only vectors in $V$. In these coordinates
\[
              F^{\rm aux}=d\sum_i Y_i l_i^e-d\sum_i v_i l_i^e .
\]
Compare coefficients of $Y_i^{d-b}$ for $0\le b\le d-1$ with those in the proposed list. The terms from groups other than $i$ do not contribute. Cancelling the binomial coefficients, which are units, and using the unimodularity of $l_i^b$, one obtains
\[
            \sum_p c_{ip}t_{ip}^b=
               \begin{cases}0&b<d-1,\\1&b=d-1.\end{cases}
\]
The Vandermonde matrix is invertible. Lemma~\ref{lem:center} gives precisely the weights of \eqref{eq:auxlist}. The coefficient with $b=d$ in each group now vanishes by centering. The remaining pure-$V$ identity says $(v_i)\in\mathcal K$. Conversely those equations and \eqref{eq:center} verify the full polynomial identity with no further constraints.

The descriptions of $v_i$ and the unordered configurations use only the original terms with their normalized $y_i$ coordinates. Consequently they agree on overlaps even if the assignments to slots have changed. For regularity of the group labels, each assignment is determined locally by a unit coordinate together with vanishing of all other $Z$ coordinates, already proved over local rings. Thus it is constant on an open neighborhood. In a fixed marking the forward and inverse operations above are regular. The finite quotient simply forgets the internal orderings. This proves Theorem~\ref{thm:aux}. \hfill$\square$

\begin{ex}
At $d=3$ each unordered configuration is given by $T^3+b_2 T+b_3$ with $4b_2^3+27b_3^2\ne0$. For the split configuration $-1,0,1$ the weights are $1/2,-1,1/2$. The identity
\[
          \tfrac12(Y-l)^3-Y^3+\tfrac12(Y+l)^3=3Yl^2
\]
shows directly why the mean is the shear parameter. In the classification there may be a different cubic polynomial for every $i$. The vector means are coupled only through $\mathcal K$.
\end{ex}

\section{All lifts of the residual terms}\label{s:res}

It remains to describe $r$ powers in $V$ whose sum $G$ gives $T(a)$ after polarization and transversal projection. Fix the transversal in the order $1,\ldots,d$. The sum is symmetric, so agreement on this transversal implies agreement on all of them. Equivalently,
\[
                            d!T(a)-G\in J.
\]
Let $\Dd(a)$ be the relative scheme of these lists with the order forgotten. Initially impose just this linear condition on the sum of $r$ points of the punctured Veronese cone in $V$. Each of the points has nonzero projection on every numbered block at every geometric point, by the rank lower bound for $T(a)$. The projected pure products form a shortest ordinary list and are independent. Thus the weighted powers are independent too, and the ordering quotient is legitimate.

The transversal projection of one power is
\begin{equation}\label{eq:proj}
      c w^d\longmapsto c w_1\otimes w_2\otimes\cdots\otimes w_d,
      \qquad w_j=\pi_j w.
\end{equation}
There is no constraint on its component in $U$. The difficult part of the quotient is that the lines in a residual matrix decomposition are only projectively specified, whereas the lift to a weighted power includes their relative scalings. We describe those scalings without choosing a global section of a projective bundle.

\subsection{The terms with fixed matrix directions}

Work on an ordered residual chart with the marking of Theorem~\ref{thm:three}. For term $l$ among the $h$ marked terms, the $A$ direction is $[f_l-z_l f_0]$. Normalize the representative of the power so that its $A$ part is exactly $f_l-z_l f_0$. This uses its unit coefficient in position $l$. The required $B,C$ parts are $\alpha_l U_l,\beta_l V_l$ with $\alpha_l,\beta_l$ arbitrary units. The remaining numbered parts are $\gamma_{lj} g_j$ for $4\le j\le d$, again with unit scalars. The $U$ part $u_l$ is arbitrary. By \eqref{eq:proj} the weight must be
\[
                      (\alpha_l\beta_l\prod_{j=4}^d\gamma_{lj})^{-1}.
\]
All the parameters are recovered by linear coordinate readings after normalization, since $U_l,V_l$ have fixed unit entries. Thus one such term contributes the constant variety
\[
                              D_1=\G^{d-1}\times U .
\]
Here and later a vector space used as a scheme denotes its affine space. All $h$ labels are intrinsic to the projected list, so their parameters will never be permuted in the final quotient.

\subsection{The terms with moving matrix directions}

Each of the remaining $R$ terms has $A$ direction $[f_0]$, and we normalize the $A$ part to $f_0$. Its $B$ part is then an actual vector in $P$, without a remaining scale ambiguity. In the fixed trivialization $H$ of Lemma~\ref{lem:big}, these parts are $H b_i$ for an ordered basis $b_1,\ldots,b_R$ of $k^R$ over the test ring. Let $b_i^\vee$ denote the coordinate column of the dual basis vector, so
\[
                 (b_i^\vee)^\tr b_j=\delta_{ij},
           \qquad \sum_i b_i(b_i^\vee)^\tr=I_R .
\]
By the decomposition of $N$ the $C$ parts have to be $\lambda_i J_0 b_i^\vee$ for units $\lambda_i$. Indeed multiplying the sum of projected products on the left by the inverse of the selected basis in $P$ recovers the weighted right rows uniquely. The remaining numbered parts are $\gamma_{ij}g_j$ as above. The weight and the direction of the entire power are
\begin{align}
 c_i&=(\lambda_i\prod_{j=4}^d\gamma_{ij})^{-1},\nonumber\\
 w_i&= f_0+H b_i+\lambda_i J_0 b_i^\vee
                    +\sum_{j=4}^d\gamma_{ij}g_j+u_i .\label{eq:decor}
\end{align}
These formulas make sense across the whole input scheme. To recover $\lambda_i$ apply a fixed left inverse of $J_0$ to the $C$ part and pair the result with $b_i$. Thus even the unit parameter has a regular inverse independent of a local choice of nonzero coordinate of $b_i^\vee$.

Put
\[
                    D_2=\G^{d-2}\times U,\qquad
                    \mathcal B_R(D_2)=\GL_R\times D_2^R .
\]
The symmetric group $\Ss_R$ acts by simultaneous permutation of the columns of the basis and their $D_2$ coordinates. It also permutes the dual basis with exactly that indexing. In particular it has no action on the completion parameter $z$.

\begin{prop}\label{prop:residual}
There is an isomorphism over $S$
\[
             \Dd\simeq X\times D_1^h
                         \times\big(\mathcal B_R(D_2)/\Ss_R\big).
\]
The last factor is smooth, geometrically integral, affine and rational with a split rational point.
\end{prop}
\begin{proof}
On an ordered piece the formulas above and their inverses give $X\times D_1^h\times\mathcal B_R(D_2)$. The inverse first projects by \eqref{eq:proj}, reads the completion $z$, then normalizes the powers and recovers the additional coordinates. Conversely these choices always give the specified transversal. The normalizations use the same distinguishing $A$ coordinate on every chart with the given marking. Taking the quotient by the stabilizer of a marking gives the displayed formula.

The group acts freely since the $b_i$ are a basis. The quotient of this affine scheme is affine, and the quotient map is finite \'etale. Smoothness and geometric integrality follow by descent and surjectivity. View the ordered variety as the open of
\[
                       (\A^R\times D_2)^R
\]
given by nonzero determinant. Restrict further to the open where the first coordinates of the $b_i$ are distinct. This is nonempty, since the first row of an invertible matrix may be any nonzero row. The unordered points are then described by a monic polynomial of degree $R$ and interpolation polynomials of degree $<R$ for all remaining coordinates. The discriminant, the determinant squared and the nonvanishing of the unit coordinates give open conditions. For instance the product of the values of a unit coordinate is the norm in the algebra of the monic polynomial. This is an open of affine space, proving rationality. A basis over $k$ together with unit coordinates one and zero $U$ parts gives a split point.
\end{proof}

\begin{rem}
Taking an unordered projective basis first, then attaching a fixed product of copies of $D_2$, would not by itself justify Proposition~\ref{prop:residual}. The parameters are carried along by the individual basis vectors, and a nonsplit basis can permute them. The simultaneous quotient in the proposition retains precisely this dependence.
\end{rem}

\section{The product and the ordering cover}\label{s:product}

For the remainder let $\mu:V^s\to J$ denote $(v_i)\mapsto d\sum_i v_i l_i^e$. Choose once and for all a linear right inverse $\sigma:J\to V^s$, possible by Proposition~\ref{prop:sparse}(a). For $v\in V^s$, let $\tau_v$ fix $V$ pointwise and map $y_i$ to $y_i+v_i$. These are additive shears, with $\tau_v^{-1}=\tau_{-v}$. Their action on the auxiliary polynomial satisfies
\[
                   \tau_v F^{\rm aux}=F^{\rm aux}+\mu(v).
\]

\begin{thm}[Explicit product]\label{thm:product}
For the forms \eqref{eq:F}, over the whole parameter base, set
\begin{equation}\label{eq:factor}
       \Rr=D_1^h\times\big(\mathcal B_R(D_2)/\Ss_R\big)
                     \times\mathcal K\times\overline{\Cc}_d^{\,s}.
\end{equation}
Then the relative unordered length-$N$ weighted list scheme is $X\times_k\Rr$. In particular the conclusion holds even above parameters where $X$ has an empty geometric fibre. All factors of $\Rr$ are smooth geometrically integral rational affine varieties with rational points.
\end{thm}

\begin{proof}
By Theorem~\ref{thm:nomix}, after a local choice of ordering exactly $r$ terms have zero $Z$ direction. This is an equality of the $Z$ coordinates to zero on the scheme. For Waring terms the common direction in all slots makes the other $ds$ directions nonzero on $Z$ in every slot. Thus the partition is locally constant on the ordered list scheme. It is invariant as a partition under change of ordering.

Let $G$ be the sum of the $r$ residual powers. We check that it defines a point of the residual list problem of Section~\ref{s:res}. The slot shears of Lemma~\ref{lem:elim} fix each residual power because its $Z$ part is zero. After the shears, each other term is killed by every transversal. The sheared total still agrees on transversals with $T(a)$. Hence $G$ has the required projections before any change of coordinates. This argument is needed since a term having nonzero $Z$ part may well have nonzero transversal before shearing.

Now put
\[
                        v=\sigma(d!T(a)-G).
\]
The remaining terms sum to $\tau_v F^{\rm aux}$. Apply $\tau_{-v}$ to each of them to obtain a shortest list for the auxiliary form. We have constructed a morphism to
\[
                         \Dd\times_k\Uu_{ds}(F^{\rm aux}).
\]
Indeed the order of the residual terms does not affect $v$, and the two sublists are taken unordered. The construction on the finite \'etale ordering cover is compatible with permutations and descends.

Conversely, given a residual list and an auxiliary list, form $v$ by the same formula, apply $\tau_v$ to the auxiliary terms, and take the union. This is a morphism by descent from the product of the two ordering covers. The sum is $F(a)$ and the auxiliary terms have nonzero $Z$ projections by Theorem~\ref{thm:aux}. Thus the residual partition is recovered exactly. Applying the inverse shear recovers the original auxiliary list. All identities hold over local rings, hence the two morphisms are inverse. Proposition~\ref{prop:residual} and Theorem~\ref{thm:aux} give \eqref{eq:factor} and every claimed property of its factors.
\end{proof}

\subsection{The ordering torsor}

Define the ordered auxiliary parameter space and its group by
\begin{align*}
  \widetilde{\Rr}
     &=D_1^h\times\mathcal B_R(D_2)\times\mathcal K\times\Cc_d^s,\\
  \Gamma&=\Ss_R\times(\Ss_d)^s\ \subseteq\ \Ss_N.
\end{align*}
Use an arrangement of $N$ positions with $h$ individually fixed positions, then $R$ positions for the matrix basis and $s$ groups of $d$ positions. The factor $\Ss_R$ permutes columns with their attached parameters. Each $\Ss_d$ permutes one configuration. No permutation of the $s$ groups is allowed because their fixed $Z$ directions are distinguished.

\begin{cor}\label{cor:order}
The ordered addition fibre is $\Ss_N$-equivariantly isomorphic to
\[
                  X\times(\Ss_N\times^\Gamma\widetilde{\Rr}),
\]
where the expression in parentheses identifies $(g\gamma,u)$ with $(g,\gamma u)$. In particular it is a disjoint union of
\[
                            \frac{N!}{R!\,(d!)^s}
\]
copies of $X\times\widetilde{\Rr}$. The ordering cover has a split point over the fixed factor defined over $k$.
\end{cor}
\begin{proof}
Choose one arrangement as above. The marked directions in $A$ and the auxiliary directions in $Z$ recover the arrangement up to $\Gamma$. The proof of Theorem~\ref{thm:product} on the corresponding open and closed piece gives precisely $X\times\widetilde{\Rr}$. All arrangements are related by permutations and the residual internal action is exactly the one displayed. For a split point take identity basis, unit coordinates one, zero vector decorations and shear kernel, and the centered configurations used in Lemma~\ref{lem:center}.
\end{proof}

\subsection{Dimension and an internal count}

Let $v=\dim V$, $u=\dim U$ and $m_j=\dim V_j$. Since the transversal space has dimension $\prod_j m_j$, we have
\[
             \dim J=\binom{v+d-1}{d}-\prod_{j=1}^d m_j,\qquad
             \dim\mathcal K=sv-\dim J .
\]
Writing $M=\dim\Rr$, the product gives
\begin{align}
 M={}&h(u+d-1)+R^2+R(u+d-2)\nonumber\\
     &{}+sv-\dim J+s(d-1).\label{eq:dimension}
\end{align}
There is a second count for the residual part. A fixed nonzero pure product in the numbered blocks has a space of weighted lifts of dimension $u+d-1$, as is seen by fixing one of the factors and choosing the other $d-1$ scales and the $U$ part. The projective basis of the residual matrix contributes $R(R-1)$ dimensions. Hence the residual count is
\[
                    (h+R)(u+d-1)+R(R-1),
\]
which agrees with the first line of \eqref{eq:dimension}. This check explains the use of actual basis vectors in \eqref{eq:decor}. Counting projective lines there without returning the missing scales would lose $R$ parameters.

\section{Parameters along pure powers}\label{s:pencil}

We now prove the rank statements at the first length beyond the prescribed fibre. The distinction between a tensor entry and a polynomial coefficient is important here. A single tensor entry projects to a product of $d$ independent linear forms under the symmetrization. The ordinary or Waring cost of that product need not be one. We will replace it by a pure power using a common change of coordinates over the parameter base.

\subsection{From a varying monomial to a varying power}

\begin{lem}\label{lem:purepencil}
In the construction for $X\to\A^b$ we may replace \eqref{eq:F} by a form
\[
                  F(0)+\sum_{j=1}^b a_j w_j^d,\qquad w_j\in V .
\]
The two families are linearly isomorphic over $\A^b$ by shears fixing $V$ pointwise. The $w_j$ may be taken linearly independent.
\end{lem}
\begin{proof}
Each parameter occurs exactly once, at an edge in the block $D_3$ in \eqref{eq:anchor}. That edge uses its own row and its own column. Neither the added coordinates nor the passage to $N_0(a)$ duplicates the parameter. By \eqref{eq:T} and \eqref{eq:F}, the coefficient of $a_j$ in $F(a)$ is
\[
                 d!\,m_j,\qquad
                 m_j=f_0 e_{\rho_j} e_{\kappa_j} g_4\cdots g_d ,
\]
where $\rho_j,\kappa_j$ are its row and column and the two coordinate vectors belong respectively to $B$ and $C$. Set
\[
                  w_j=f_0+e_{\rho_j}+e_{\kappa_j}
                                     +\sum_{l=4}^d g_l.
\]
These vectors are independent by their projections onto the distinct row coordinates. The only monomial meeting all numbered blocks in $w_j^d$ is $m_j$, with coefficient $d!$. Hence $w_j^d-d!m_j\in J$. Define
\[
                    v(a)=\sum_j a_j\sigma(w_j^d-d!m_j).
\]
Since $\tau_{v(a)}$ fixes $V$ and adds $\mu(v(a))$ to $F^{\rm aux}$, it takes $F(a)$ to the asserted family. Its inverse is $\tau_{-v(a)}$. Both act on list schemes by the same changes in every slot, so preserve individual powers, ordinary pure tensors, the ordering action and the splitness of every list. These identities are polynomial in all parameters.
\end{proof}

A separate fixed change of basis inside $V$ can now turn the independent $w_j$ into coordinate vectors. In those coordinates the only varying coefficients are diagonal pure powers. In particular a pencil needs only one varying diagonal coefficient.

\subsection{Making a failed point condition cost one}

Present $X\to\A^b$ as
\[
        X=\Spec k[a_1,\ldots,a_b,x_1,\ldots,x_m]/(f_1,\ldots,f_c).
\]
Adjoin one more parameter $t$. Let $\widehat X\to\A^{b+1}$ be defined by the equations
\begin{equation}\label{eq:switch}
                      t f_j(a,x)=0,\qquad 1\le j\le c .
\end{equation}
At $t=1$ the fibre is exactly $X$ scheme-theoretically. At $t=0$ the equations vanish and there is a section $x=0$. These claims hold after arbitrary base change. In particular no hypothesis on the existence of a rational point of the original total space has been imposed.

\begin{proof}[Proof of Theorem~\ref{thm:family}]
Apply Theorem~\ref{thm:product} and Lemma~\ref{lem:purepencil} to $\widehat X$. In the resulting coordinates write the form as
\[
                   B+\sum_{j=1}^b a_j w_j^d+t w_0^d.
\]
The numbers of missing entries and auxiliary powers are fixed throughout. Specialize to $t=1$, so that $F_*=B+w_0^d$. The list description gives precisely $X\times_k\Rr$ by \eqref{eq:switch}. All fibres are concise and absolutely irreducible by Lemma~\ref{lem:concise} and invertibility of the coordinate changes.

For $a\in K^b$, if $X_a(K)$ is nonempty, Proposition~\ref{prop:attain} gives length $N$, which is minimal even for ordinary rank. If $X_a(K)$ is empty there can be no ordinary length-$N$ list, by that same proposition. The section at $t=0$ gives a split length-$N$ list for $F_a-w_0^d$. Adding $w_0^d$ gives length $N+1$ for $F_a$. Since a weighted power polarizes to an ordinary pure tensor, both ranks equal $N+1$. The relative isomorphism of schemes follows from the explicit formulas over $S$ followed by restriction to $t=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use Theorem~\ref{thm:family} with $b=0$. Geometric nonemptiness gives both geometric ranks $N$. The product projects every unordered rational point to $X$, including points represented by nonsplit configurations. A rational point of $X$ gives a split list by Corollary~\ref{cor:order}. Alternatively one can use the explicit choices of bases and centered scalars in Proposition~\ref{prop:attain}. Polarization gives the ordinary list, and the converse for ordinary lists follows by slot elimination. The assertion on the two possible ranks was just proved.
\end{proof}

\begin{cor}\label{cor:threejump}
The three-way construction can also realize either of two consecutive ranks over all extensions, with each parameter varying just a single entry. Its full unordered length-$r$ scheme is $X\times(\Bb_R/\Ss_R)$.
\end{cor}
\begin{proof}
Apply Theorem~\ref{thm:three} to \eqref{eq:switch} and restrict to $t=1$. The difference of the two tensors at $t=1$ and $t=0$ is a single coordinate tensor. The point at $t=0$ and the equivalence of Corollary~\ref{cor:threefield} give the exact assertion without a shear.
\end{proof}

\subsection{Local and nonlocal coefficient rings}

For a nonzero commutative $k$-algebra $D$ define ordinary cost to be the least number of products of vectors over $D$ adding to the given tensor. Define weighted cost using terms $c w^d$ with $c\in D$. In these definitions arbitrary coefficients are allowed, including nonunits. These are definitions by expressions in free modules, without passage to a quotient of projective configurations.

\begin{prop}\label{prop:ring}
For the family of Theorem~\ref{thm:family} and $a\in D^b$ the weighted cost is $N$ if $X_a(D)\ne\varnothing$ and $N+1$ otherwise. The same holds for ordinary cost over a nonzero local $k$-algebra. Over an arbitrary nonzero $D$, an ordinary expression of length $N$ forces a Zariski local section of $X_a$ near each point of $\Spec D$.
\end{prop}

\begin{proof}
The lower bound $N$ follows by reduction to any residue field. In an expression of length $N$, no term can vanish in any residue field. For a weighted term its scalar is consequently a unit and its vector is unimodular, since the coordinate ideal belongs to no maximal ideal. The expression gives a point of the ordered scheme and hence a $D$-point of $X_a$ by the product. Conversely a $D$-point of $X_a$ gives an expression using the fixed basis and constants of the construction. To see that the result is a global expression in vectors, use the prescribed representatives $f_l-z_lf_0$ and $f_0$, the split injections $H,J_0$, and constant centered scalars. All are defined over $D$. The same observation at $t=0$ gives the upper bound $N+1$ without any solubility assumption.

For an ordinary length-$N$ expression, choose pivots in the residue field at a point, invert their determinants on a neighborhood and apply Lemma~\ref{lem:elim}. The transversal now gives a length-$r$ expression of $T$ with the parameter $t=1$. Invert the needed projected determinant in Theorem~\ref{thm:three} near that point. Formula \eqref{eq:contract} yields the desired point on $\widehat X_{a,1}=X_a$ over the neighborhood. If $D$ is local one may use the closed point and all these determinants are units in $D$ itself.
\end{proof}

The local qualification on the last argument is deliberate. Slot elimination for ordinary decompositions can use different transversals. Their decoded points are not required to agree in this proof. The global projection for weighted powers instead comes from the entire unordered scheme.

\section{Fields of definition of the summands}\label{s:galois}

Let $K/k$ be a field extension and $a\in K^b$. A $K$-point of $\Uu_N(F_a)$ determines a finite Galois set of $N$ summands over a separable closure $K^{\rm sep}$. A finite Galois set means a finite set with continuous action of the absolute Galois group. Equivalently it is the set of geometric points of a finite \'etale $K$-scheme \cite{SGA}. A weighted tensor point remembers its coefficient, but by independence of the list the Galois action is already determined by the directions.

\begin{thm}\label{thm:galois}
If $X_a(K)$ is empty there is no Galois-stable unordered length-$N$ list. Otherwise the possible Galois sets of summands are precisely
\[
      \{\text{$h$ fixed points}\}\ \sqcup\ \Omega_R\
                           \sqcup\ \bigsqcup_{i=1}^s\Omega_{d,i},
\]
where $\Omega_R$ is arbitrary of size $R$ and the $\Omega_{d,i}$ are arbitrary of size $d$. They may be chosen independently as actions of the same absolute Galois group, above any prescribed $K$-point of $X_a$.
\end{thm}
\begin{proof}
For necessity, Galois stability gives a rational point of the quotient by finite \'etale descent. The projection to $X_a$ gives a rational point there. The marking and $Z$ directions in Corollary~\ref{cor:order} give the asserted partition into invariant subsets. In particular the fixed labels cannot be permuted by the action on a matrix basis.

For sufficiency let $\Omega$ be any one of the specified finite Galois sets of size $m$. In its finite \'etale algebra choose an element whose geometric evaluations $\theta_\omega$ for $\omega\in\Omega$ are all distinct. Such elements exist because the discriminant is a nonzero polynomial on the underlying affine space of the algebra. After extending to $K^{\rm sep}$ its nonvanishing is just avoidance of the pairwise diagonals, and $K$ is infinite.

For $\Omega_R$ take the columns
\[
          (1,\theta_\omega,\ldots,\theta_\omega^{R-1})^\tr .
\]
Their determinant is a Vandermonde product and the Galois action on the columns is the prescribed action. Use constant unit coordinates and zero vector decorations in \eqref{eq:decor}. For each $\Omega_{d,i}$ use the values $\theta_\omega$ for its own algebra, and subtract $\sum_\omega\theta_\omega/d$. They give a centered configuration with the prescribed action. Choose kernel vector zero. All formulas commute with the Galois action, including the shear depending on the residual sum. Distinct parameters give the corresponding distinct terms by the inverse formulas. This realizes the proposed disjoint union.
\end{proof}

\begin{cor}
For an ordered choice of the $h$ labels, a finite \'etale algebra of degree $R$ and finite \'etale algebras of degrees $d$ indexed by $1,\ldots,s$, existence of a minimum configuration of this type is equivalent to $X_a(K)\ne\varnothing$. If $X_a(K)$ contains a Zariski dense subset of $X_a$, such configurations are Zariski dense in $\Uu_N(F_a)$.
\end{cor}
\begin{proof}
Only density remains. For a fixed algebra of degree $R$, replace the Vandermonde column construction by $R$ freely chosen elements of that algebra, read on each of its geometric points. Require that the resulting $R$ columns form a basis. This is a nonempty open in an affine $K$-space. Choose the decorations in the same algebra, requiring nonzero norms of unit coordinates. For each degree-$d$ algebra use its trace-zero hyperplane and remove the discriminant. After base change to a splitting field these are exactly the ordered coordinates above the given factors. Hence the maps to the unordered factors are dominant. Rational points are dense in the indicated opens by infinitude of $K$. Taking products with the given dense subset proves the claim.
\end{proof}

\section{The support locus and its projective closure}\label{s:vsp}

We compare weighted terms with the incidence of supports. This step specifies which scheme structure on a support locus is being prescribed. We work first with a fixed form over $k$ of geometric rank $N$. No special feature of \eqref{eq:F} is needed for this comparison.

\subsection{The independent open}

Let $H^\circ\subset\Hilb^N(\PP E)$ be the open of reduced geometric configurations with independent Veronese images. In families the first condition says that the universal finite flat scheme is \'etale. The relative ordering scheme of the points gives a finite \'etale cover of degree $N!$. It is the corresponding open of $(\PP E)^N$ of distinct ordered points. This follows either by the Hilbert functor of disjoint unions of sections or by splitting a finite \'etale family locally. See \cite{Groth,Stacks} for the Hilbert scheme and the underlying representability results.

On the ordered cover let $L_i$ denote the tautological line of the $i$-th point. Independence means that the map of vector bundles
\[
                     \bigoplus_{i=1}^N L_i^{\otimes d}
                        \longrightarrow \Sym^d E\otimes\oo
\]
has a locally free cokernel and is injective on every geometric fibre. Write $\mathcal A$ for its image. It descends to $H^\circ$, as the construction is symmetric. Define $H^\circ_F$ by the zero scheme of the section given by $F$ in the quotient by $\mathcal A$. This is the incidence of independent supports spanning $F$ with its natural linear equations.

\begin{prop}\label{prop:support}
For geometric minimum $N$, the morphism forgetting the weights identifies $\Uu_N(F)$ with $H_F^\circ$ as schemes.
\end{prop}
\begin{proof}
By Lemma~\ref{lem:ind} the directions of the ordered powers in a list are distinct and independent after the Veronese map. Their sum lies in $\mathcal A$. Conversely, on the ordered cover of the zero scheme, $F$ lifts uniquely through the displayed bundle map. The coordinates of this lift are obtained on every maximal-minor open by inversion. They agree identically on overlaps by injectivity. At no geometric point can any coordinate be zero, since this would give an expression of length at most $N-1$. Thus each gives a generator in its line bundle and hence a point of the punctured cone. These maps are inverse before descent and commute with permutation.
\end{proof}

This argument proves the same comparison on a relative threshold scheme whenever there is a common geometric lower bound $N$ in all fibres. The locus in question is then empty at any parameter where the actual geometric minimum exceeds the bound.

\subsection{Which closure is used}

An independent support is a reduced scheme of $N$ points after extension to an algebraic closure. Its definition over $k$ need not involve $N$ individual $k$-points. Define
\[
              \VSP(F,N)=\big(\overline{H_F^\circ}\big)_{\rm red}
                              \ \subset\ \Hilb^N(\PP E).
\]
Equivalently take the reduced closure of its geometric locus and descend it. Over a characteristic-zero field this commutes with extension to an algebraic closure. For example, schematic closure along the open can be computed by kernels on affine charts covered by finitely many distinguished opens, so commutes with flat scalar extension. A reduced finite-type algebra over a perfect field is geometrically reduced.

The incidence description agrees on the independent locus with the usual condition of apolarity. To see this directly over a field, a degree-$d$ homogeneous operator annihilates the span of the $d$-th powers precisely if its associated polynomial vanishes at all the support points, by evaluation. The pairing between degree-$d$ operators and forms is perfect in characteristic zero. Hence the degree-$d$ vanishing ideal annihilates $F$ exactly when $F$ lies in the span. Multiplying an operator of smaller degree in the vanishing ideal by all complementary operators gives the corresponding lower-degree assertion by perfect pairing. Operators of larger degree always annihilate $F$. The same calculation on the independent open in families uses the locally split evaluation map in degree $d$.

Off this open, incidence conditions for nonreduced apolar schemes and for degenerations with prescribed Hilbert function can give different parameter spaces. See \cite{RS,BBap,HMV} for the surrounding geometry. Proposition~\ref{prop:support} gives no classification of all such boundary points. In particular one should take the nilpotent conclusion of Theorem~\ref{thm:main} on the indicated incidence scheme before reduction.

\begin{proof}[Proof of Corollary~\ref{cor:vsp}]
Take a nonempty affine open $X$ of $Y$. The independent support locus constructed from $X$ is $X\times\Rr$ by Proposition~\ref{prop:support} and Theorem~\ref{thm:main}. It is geometrically integral. It is closed in $H^\circ$ and therefore open dense in its projective closure. The reduced closure is geometrically integral and its function field is $k(Y)$ with $M$ independent variables adjoined, by the rationality of \eqref{eq:factor}.

Let $Z_0$ be a smooth projective model of this closure. It is birational to $Y\times\PP^M$ over $k$. Apply the Lang--Nishimura principle in both directions after extension to any $K/k$ \cite{Nishimura}. For completeness, if a smooth integral $K$-variety $B$ has a rational point $b$ and a rational map to a proper variety $C$, one can produce a $K$-point of $C$ as follows. In positive dimension the completion at $b$ is a power series ring over $K$. Choose a nonzero regular germ $f$ such that the rational map is defined on the local open where $f\ne0$. Substitute $x_i=\lambda_i t$ in regular parameters, choosing $\lambda_i\in K$ so that the least nonzero homogeneous piece of $f$ does not vanish. Infinitude of $K$ suffices. The resulting arc has generic point in the domain of the map. Properness extends the image to the closed point of $\Spec K[[t]]$, with residue field $K$. In dimension zero the rational map is already defined at $b$. This proves the principle in the cases used here. Finally $Y\times\PP^M$ has a $K$-point exactly when $Y$ does.
\end{proof}

\begin{cor}\label{cor:index}
For smooth projective geometrically integral $Y$, the index and the set of finite extension fields admitting points of $Y$ coincide with those of every smooth projective model in Corollary~\ref{cor:vsp}. Over an algebraically closed field of characteristic zero the varieties of sums of powers in any one degree $d\ge3$ include models of arbitrarily large irregularity.
\end{cor}
\begin{proof}
The index is the greatest common divisor of degrees of closed points. Equivalently it is the greatest common divisor of degrees of finite extensions admitting a point, by the residue field of the image. Use Corollary~\ref{cor:vsp}. For the second statement take $Y$ to be a smooth projective curve of genus $g$ and use $Y\times\PP^M$ as the smooth projective model. Its irregularity is $g$ by the product formula. Smooth projective models birational to it have the same irregularity, for instance by birational invariance of regular one-forms and Hodge symmetry after descent to a finitely generated subfield and embedding into $\CC$ \cite{Hartshorne,Voisin}.
\end{proof}

\begin{rem}
The family of cubic forms here grows in the number of variables. The statement does not conflict with rationality, rational connectedness or uniqueness statements for special formats or general forms in fixed dimensions \cite{MM,Ballico}. In our construction the polynomial is linear in the whole group of variables $y_i$, so all second derivatives within that group vanish. The full form nevertheless has no constant-coefficient first-order annihilator.
\end{rem}

\section{Local geometry and families of singularities}\label{s:local}

The product gives a description of neighbourhoods at \emph{all} shortest lists. We record several consequences with enough precision to distinguish the ordered space, the unordered space and the parameter fibres.

\begin{prop}\label{prop:local}
Let $X$ and $F$ be as in Theorem~\ref{thm:main}. Let $M$ be as in \eqref{eq:dimension} for the chosen construction. For an extension $K/k$, write $z=(x,u)$ for a $K$-rational point of $\Uu_N(F)_K$ in product coordinates. Then
\begin{equation}\label{eq:completion}
             \widehat{\oo}_{\Uu_N(F)_K,z}
               \simeq \widehat{\oo}_{X_K,x}[[t_1,\ldots,t_M]].
\end{equation}
At every ordered $K$-point above $z$ the same formula holds. The smooth locus is $X_{\rm sm}\times\Rr$ on the unordered space. For the relative construction the analogous assertions hold fibrewise, and the relative smooth locus is the preimage of the smooth locus of $X\to S$.
\end{prop}
\begin{proof}
Use \'etale coordinates at $u$ on the smooth variety $\Rr_K$, translating the image of $u$ to the origin. Pullback along $X_K$ gives the completed local ring of $X_K\times\A^M$ at $(x,0)$ since the residue fields agree. This is the displayed power series ring. The ordering map is finite \'etale, which gives the ordered assertion at rational lifts. The smooth locus assertion follows also from regularity after a power series extension and perfectness of $K$.

For the relative statement one direction is stability of smoothness under products with a smooth $k$-scheme. For the converse at a point one may use the criterion of flatness and geometric regularity of the fibre for morphisms locally of finite presentation \cite{Stacks}. The projection to $X$ is smooth and surjective. Its local maps are faithfully flat, so flatness over the base at the point of the product descends to the point of $X$. On the geometric fibre regularity descends along the same smooth projection. Equivalently one may work after an \'etale chart with a polynomial extension. This gives the full locus.
\end{proof}

For example, the Zariski tangent dimension and local dimension both increase by $M$. Their difference is unchanged. At a geometric point the Hilbert--Samuel series of the local ring, in the convention of the Hilbert series of the associated graded ring, is multiplied by $(1-z)^{-M}$. Indeed taking associated graded in \eqref{eq:completion} adjoins $M$ degree-one variables. In particular multiplicity is unchanged. These consequences apply even along intersections of irreducible components, where a description of only one branch would give a different answer.

\begin{cor}\label{cor:global}
Over an algebraic closure the irreducible components of $\Uu_N(F)$ correspond bijectively to those of $X$. For any nonempty collection of those components, their scheme-theoretic intersection with the reduced component structures is the corresponding intersection on $X$ times $\Rr$. The nilradical of the unordered scheme is the extension of the nilradical of $X$.
\end{cor}
\begin{proof}
Products with the geometrically integral smooth factor preserve integrality of components and preserve proper containment of closed subsets by surjectivity. Extension of ideals commutes with sums, giving the intersection assertion. For the last statement, the extended nilradical is nilpotent since the schemes are Noetherian and the quotient is reduced by smoothness over a reduced scheme. This argument also proves the nilradical assertion over $k$.
\end{proof}

\subsection{Prescribed intersection patterns}

Here is an application which distinguishes an entire incidence theorem from a local singularity theorem. For any finite abstract simplicial complex $\Delta$ with at least one vertex, we can arrange that the nerve of the irreducible components of the geometric unordered minimum scheme is exactly $\Delta$. We can also make each nonempty intersection smooth and rational.

Index the maximal faces of $\Delta$ by $1,\ldots,f$. In $\A^f$ with coordinates $x_j$, impose $\sum_j x_j=1$. For a vertex $v$ take the affine linear subspace $L_v$ supported on the coordinates of maximal faces containing $v$. For a set of vertices $I$ the intersection of the $L_v$, $v\in I$, is nonempty precisely when some maximal face contains $I$. Each nonempty intersection is affine linear. To prevent one $L_v$ from being contained in another, attach one additional free coordinate peculiar to $v$, set to zero on all the other subspaces. The enlarged $L_v$ are pairwise incomparable and the intersections for at least two vertices are unchanged. Take their reduced union $X$.

By Corollary~\ref{cor:global} this gives the requested nerve. The scheme intersections of the component subspaces are defined by sums of linear ideals, so are reduced. After the product they are smooth and rational. This permits, for example, arbitrarily long cycles of components with no triple intersections even when the degree of the polynomial is three.

\subsection{Jet lifting across the parameter base}

For an affine $k$-scheme $B$ write $J_m B$ for its ordinary jet scheme representing $D\mapsto B(D[t]/t^{m+1})$. We use the convention $J_0B=B$. Products commute with this functor by definition, so
\[
                J_m\Uu_N(F)\simeq J_m X\times J_m\Rr .
\]
The second factor is smooth of dimension $(m+1)M$ by \'etale coordinates. In particular for a fixed $x$ and a specified point of the auxiliary factor the lifting problems for prescribed jets in $X$ are exactly the lifting problems for the first coordinates in the decomposition space. Any compatible lifting of these coordinates can be accompanied by a lift of the auxiliary coordinates by smoothness. The same reasoning works for general finite local test algebras \cite{Mustata}. The product identification over arbitrary base schemes means that this comparison also holds with the parameter jet specified in advance.

\section{Examples and arithmetic consequences}\label{s:examples}

\subsection{A pencil detecting squares}

Apply Theorem~\ref{thm:family} to the affine line over the affine line given by $x^2=a$. For every $d\ge3$ we obtain a pencil
\[
                            F_a=F_*+a w^d
\]
with rank $N$ over $K$ for $a\in\{x^2:x\in K\}$ and $N+1$ otherwise. Every geometric fibre has rank $N$. The product theorem describes three different phenomena in this single family.

\begin{enumerate}
\item If $a$ is a nonzero square, there are exactly two geometric components of the unordered minimum scheme. Both are defined over $K$, are smooth and rational, and have split points.
\item If $a$ is a nonsquare, the two components are exchanged over the quadratic extension adjoining a square root. There is no unordered $K$-point of length $N$. Allowing the terms of a list to be individually defined over an extension does not remove this obstruction.
\item At $a=0$ the whole fibre is a double structure on a smooth rational scheme. At every $K$-point the completed local ring is
\[
                          K[[x,t_1,\ldots,t_M]]/(x^2).
\]
The total space of the unordered family is smooth, since it is a product with the line having coordinate $x$.
\end{enumerate}

The infinitesimal distinction can be seen without any singularity criterion. Over $K[\epsilon]/(\epsilon^2)$ a point at $x=0$ of the zero fibre has the lift $x=\epsilon$. It does not extend, with the same first jet and with $a=0$, to $K[\epsilon]/(\epsilon^3)$. In contrast if $a$ is allowed to become $\epsilon^2$, that same first jet lifts with $x=\epsilon$. The product identifies these two deformation problems at every minimum list whose auxiliary coordinates are kept fixed.

More generally for $x^m=a$, $m\ge2$, the parameter zero gives a fibre with constant nilpotence order $m$. Distinct root components in a geometric nonzero fibre are permuted exactly as the roots. This permutation of \emph{components} is separate from the action on the summands of an individual rational list in Theorem~\ref{thm:galois}.

\subsection{A failure over the rationals with local split lists}

Consider the finite \'etale affine scheme over $\QQ$ given by
\begin{equation}\label{eq:localexample}
                (x^2-13)(x^2-17)(x^2-221)=0 .
\end{equation}
It has no rational point. It has a point over every completion. Over the reals this is immediate. At an odd prime $p$ different from $13,17$, the two nonzero residue classes of $13$ and $17$ either include a square or are both nonsquares, in which case their product is a square. Lift by the simple-root form of Hensel's lemma. At $13$, use $17\equiv4\bmod 13$. At $17$, use $13\equiv8^2\bmod17$. At $2$ the unit $17$ is one modulo eight, hence is a square in $\QQ_2$ \cite[Chapter II]{Serre}.

\begin{cor}
For every $d\ge3$ there is a concise absolutely irreducible rational form of degree $d$ with both ranks $N$ over every completion of $\QQ$ and both ranks $N+1$ over $\QQ$. Every completion admits a split length-$N$ list. Over $\QQ$ there is no Galois-stable unordered list of length $N$. The smooth unordered minimum scheme has six geometric components.
\end{cor}
\begin{proof}
Use \eqref{eq:localexample} as $X$ in Theorem~\ref{thm:main}. Its six geometric points are simple and distinct. The product and the field criterion prove all assertions.
\end{proof}

There is also a version with constant rational rank and a local discrepancy in smoothness. Adjoin the disjoint component $\Spec\QQ[z]/(z^m)$ with $m\ge2$ to \eqref{eq:localexample} before applying the construction. This gives a split rational optimum, but every rational unordered optimum has completed local ring
\[
                       \QQ[[t_1,\ldots,t_M,z]]/(z^m).
\]
Over each completion there is a smooth split optimum, since the finite \'etale component has a point. The construction permits the order of the common rational thickening to be prescribed independently of the degree of the form.

\subsection{Residue fields and degrees}

Let $X$ now be an arbitrary nonempty affine finite-type scheme over $k$. There are maps over $k$
\[
             X\longrightarrow\Uu_N(F)\longrightarrow X
\]
whose composite is the identity, and the first map can lift to the ordered space. The same statement holds over the parameter base in Theorem~\ref{thm:family}. Thus points over an extension $K$ can be transferred in either direction. This is weaker than identifying the fields of definition of all individual points. A factor of positive dimension can add closed points even when $X$ is just a point. The following consequences take that distinction into account.

\begin{prop}\label{prop:degrees}
Suppose $X$ is geometrically nonempty. Its least closed-point degree and the greatest common divisor of its closed-point degrees equal the corresponding invariants of both the ordered and the unordered minimum scheme. Suppose further $X(k)=\varnothing$. For every finite extension $L/k$ with no proper intermediate field, a closed point of residue field isomorphic to $L$ occurs on $X$ if and only if one occurs on the unordered minimum scheme, equivalently on the ordered one.
\end{prop}
\begin{proof}
All three schemes have the same nonempty set of degrees of finite extensions over which they have a point. A point over a finite extension has closed image and the degree of its residue field divides the extension degree. The least degree and greatest common divisor therefore have the indicated descriptions. In the last assertion the only possible proper subfield of $L$ containing $k$ is $k$ itself. Since none of the three schemes has a $k$-point, the image of an $L$-point has full residue field.
\end{proof}

\begin{ex}
Over $k=\QQ$ let $X=\Spec \QQ[x]/(x^m-2)$ for $m\ge2$. Eisenstein's criterion at $2$ gives least closed-point degree $m$. Thus even for cubic forms the minimum degree of a field over which an entire unordered shortest list is defined can be arbitrarily large. A split list already exists over a field of that degree. The integer $m$ here controls the field of the configuration, whereas the integers $R,d$ in Theorem~\ref{thm:galois} describe the remaining permutation choices over that field.
\end{ex}

\section{Real loci and the topology of ordered lists}\label{s:real}

Suppose $k=\RR$ and give the real points their Euclidean topology. The ordered product formula gives an explicit homotopy type. Write $\mathrm{SO}(R)$ for the real special orthogonal group, with $\mathrm{SO}(1)$ a point.

\begin{thm}\label{thm:real}
For the form of Theorem~\ref{thm:main} over $\RR$, the real ordered minimum space has the homotopy type of a disjoint union of
\[
                    \frac{N!}{R!}\,2^{\,1+h(d-1)+R(d-2)}
\]
copies of $X(\RR)\times\mathrm{SO}(R)$. For a family the same description holds fibrewise, with a homotopy equivalence that is a product over the real base.
\end{thm}
\begin{proof}
The space in Corollary~\ref{cor:order} is a disjoint union of $N!/(R!(d!)^s)$ ordered pieces. Each centered configuration of $d$ distinct real scalars lies in one of $d!$ chambers according to its order. Every chamber is a nonempty convex open in a linear hyperplane. All vector space factors are contractible. Each nonzero real scalar has two choices of sign, each defining a contractible component. Their number of slots is $h(d-1)+R(d-2)$. Finally $\GL_R(\RR)$ deformation retracts onto $\mathrm O(R)$ by polar decomposition, with the two components each homeomorphic to $\mathrm{SO}(R)$. Multiplying the counts cancels the factors $(d!)^s$. All deformations can be made on the fixed factors, so are independent of the input point and the base parameters.
\end{proof}

The corresponding real points of the unordered scheme include nonsplit configurations. In particular it would be incorrect to divide the number in Theorem~\ref{thm:real} by $N!$ to compute the number of real components of that scheme. We can describe the splitting distinction explicitly. The next statement concerns the finite \'etale algebra of the residual basis and the $s$ auxiliary groups, leaving the $h$ marked summands fixed.

\begin{prop}\label{prop:realtype}
For integers
\[
          0\le c_0\le\lfloor R/2\rfloor,\qquad
          0\le c_i\le\lfloor d/2\rfloor\quad(1\le i\le s),
\]
the locus with $c_0$ conjugate pairs in the residual basis and $c_i$ conjugate pairs in auxiliary group $i$ is open and closed in the real unordered minimum space. If $X(\RR)$ is nonempty, every one of these loci is nonempty and projects onto $X(\RR)$.
\end{prop}
\begin{proof}
The ordering map on complex points is locally a covering, by finite \'etaleness or directly by separating a finite set of coordinates. In a small neighborhood of a real configuration choose disjoint neighborhoods of its complex terms, taken to each other by conjugation according to the original permutation. A nearby real unordered configuration has exactly one term in each neighborhood. The same conjugation pattern persists. This proves local constancy. Conversely choose the product of the needed numbers of copies of $\RR$ and $\CC$ as the real \'etale algebra of each group and use Theorem~\ref{thm:galois}.
\end{proof}

\subsection{An explicit topological consequence}

Suppose $X(\RR)$ is nonempty and has finitely many connected components. Since $\mathrm{SO}(R)$ is connected, the number of connected components of the ordered space is the displayed integer of Theorem~\ref{thm:real} times the number of connected components of $X(\RR)$. The connectivity used here follows, for example, by reducing a positively oriented orthonormal basis to the coordinate basis by plane rotations. More generally the projection onto $X(\RR)$ induces a split injection of cohomology rings into that of the ordered space, using any constant real choice of auxiliary coordinates.

For example let $X$ be the sphere $\sum_{j=0}^m x_j^2=1$ for $m\ge1$. In each ordered piece and each choice of chambers and signs the sphere factor survives even after deforming the basis to an orthogonal one. The degree-$m$ class from the sphere is detected by restricting to a single fixed basis and configuration. This gives nonzero cohomology in arbitrarily high prescribed degree for shortest decompositions of real cubics, with the class already present on one connected component.

\section{Which rank loci occur on diagonal families?}\label{s:loci}

The construction gives a converse to the elementary observation that a rank upper bound can be written using polynomial equations. The converse has a useful uniformity feature. One and the same family works simultaneously for all coefficient algebras in the specified category.

For a fixed $b$, a system of existential polynomial equations over $k$ specifies, for every $k$-algebra $D$, a set
\[
 P(D)=\{a\in D^b\mid \exists x\in D^m,\ 
            f_1(a,x)=\cdots=f_c(a,x)=0\}.
\]
There is no bound on $m,c$ or the degrees, but the finite system is fixed as $D$ varies. A \emph{diagonal family} here means a polynomial whose variable coefficients have the form
\[
                       B+\sum_{j=1}^b a_j e_j^d
\]
for distinct members $e_j$ of a fixed basis. The remaining coefficients in $B$ are arbitrary constants.

\begin{thm}\label{thm:locus}
Fix $d\ge3$ and $b\ge0$. On the category of nonzero commutative $k$-algebras, the predicates $P$ given by existential polynomial equations are precisely the lower-cost loci of diagonal families of degree $d$ whose weighted costs are confined to two consecutive values $N,N+1$. One can require all of the following simultaneously.
\begin{enumerate}
\item The geometric forms are concise and absolutely irreducible.
\item On every nonzero local $k$-algebra the ordinary cost of the polarization agrees with the weighted cost.
\item A further diagonal term, independent of $a$, can be subtracted to give an expression of cost $N$ over the entire polynomial ring $k[a_1,\ldots,a_b]$.
\item The relative unordered length-$N$ scheme is the affine scheme of the displayed equations times a fixed smooth rational variety.
\end{enumerate}
On fields or on nonzero local $k$-algebras the same classification holds using ordinary cost instead.
\end{thm}
\begin{proof}
For any fixed family of degree $d$, existence of an expression of weighted cost at most $N$ is the system obtained by equating coefficients of
\[
                B+\sum_{j=1}^b a_j e_j^d
                       =\sum_{i=1}^N c_i
                         \left(\sum_{\nu=1}^{\dim E} x_{i\nu}e_\nu\right)^d .
\]
Zero terms are allowed here. For ordinary cost use independent vectors in the $d$ slots and equate tensor entries. On the two-value promise these tests pick out exactly the lower cost.

In the opposite direction take the equations defining $P$ for the presentation in \eqref{eq:switch}. Lemma~\ref{lem:purepencil} gives linearly independent directions including the switch direction. Use one fixed basis containing all of them. Theorem~\ref{thm:family} and Proposition~\ref{prop:ring} give the required simultaneous properties. The global expression for the family with the switch term removed uses the section $x=0$ over the polynomial ring. Its cost cannot be smaller by specialization to a field.
\end{proof}

In contrast to a complexity equivalence, this result concerns the predicates themselves, with identical parameter values on both sides. No bound on the time needed to choose the general powers in Proposition~\ref{prop:sparse} is implicit.

\begin{cor}\label{cor:real}
Over a real closed field $k$ the lower-rank sets in $k^b$ of the diagonal families in Theorem~\ref{thm:locus} are exactly the semialgebraic sets over $k$. Over an algebraically closed field of characteristic zero they are exactly the constructible sets over $k$. In each case ordinary rank and weighted rank can be required to agree everywhere on $k^b$.
\end{cor}
\begin{proof}
Over a real closed field the projection theorem for semialgebraic sets \cite{BCR} gives one inclusion. In the other direction replace $f>0$ by existence of $y$ with $fy^2=1$, and $f\ge0$ by $f=y^2$. Disequality is expressed by $fy=1$. Put a Boolean combination in disjunctive normal form and introduce separate witnesses in each conjunction. A finite union of equation systems over fields is encoded by adjoining idempotents $\delta_i$, one per system, with
\[
         \delta_i^2=\delta_i,\qquad \sum_i\delta_i=1,\qquad
         \delta_i\delta_j=0\quad(i\ne j).
\]
Multiply each equation by its system's idempotent. Exactly one system is selected and the unused witnesses may be zero. Apply Theorem~\ref{thm:locus}.

Over an algebraically closed field use Chevalley's theorem for the forward inclusion \cite{Stacks}. A constructible set is a finite union of intersections of polynomial zero sets with principal opens. The same disequality and union constructions suffice.
\end{proof}

\begin{ex}
On the real line take any finite union of intervals and individual points with prescribed endpoints in $k$, with either choice of inclusion at each finite endpoint. It occurs as the lower-rank set of a single pencil $B+a e_1^d$. Over an algebraically closed field every such lower-rank set on a line is finite or cofinite. This difference concerns the projection to the parameter. The equations for the full list scheme make sense before taking either kind of rational point.
\end{ex}

\section{Scope of the construction}\label{s:scope}

There are three different uses of the word minimum in the preceding arguments. It is helpful to distinguish them when comparing the construction with questions about rank and border rank.

First, $r$ is a lower bound on the length of an ordinary list for $T(a)$. Equality identifies a completion of a matrix. The independent products in that list control the coefficients in \eqref{eq:inject}. The fact that the only pure directions in the complementary span are the displayed products is stronger than independence. It was obtained from the two quotient spaces in Lemma~\ref{lem:sep}.

Second, $N$ is a geometric minimum for $F_a$ when the prescribed fibre is geometrically nonempty. The scheme in Theorem~\ref{thm:product} is the fibre at this length. In particular it can be nonreduced even though every geometric summand lies at a smooth point of its punctured Veronese cone. None of our arguments assumes transversality of the addition map at a list.

Third, the minimum over a particular field may be $N+1$. In this case the ordering cover at length $N$ has no rational point, and even the geometric lists at length $N$ cannot be chosen as a Galois-stable set. The one extra power supplies a field expression at length $N+1$. Its existence says nothing about the possible geometry of all length-$(N+1)$ expressions.

The dimensions of the auxiliary spaces grow with the chosen equations. A smaller construction would require balancing multiplication surjectivity against the exclusion of low flattening rank in Proposition~\ref{prop:sparse}. Another problem is to control the reduced closure of the support incidence more finely than up to birational equivalence. The proof here controls the entire open incidence scheme and, in the integral case, the function field of its reduced projective closure. It leaves the additional degenerations at the boundary undetermined.

\paragraph{Provenance.}
The mathematical development, exposition and internal checks were carried out with generative AI under the direction of the contributor. No human authorship is claimed. The arguments are presented for independent mathematical review.

\end{document}